\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,array,microtype,mathtools}
\usepackage[dvipsnames]{xcolor}
\PassOptionsToPackage{hyphens}{url}
\usepackage{hyperref}
\definecolor{darkblue}{rgb}{0,0,0.7}
\hypersetup{colorlinks=true,citecolor=darkblue,linkcolor=darkblue,urlcolor=darkblue,
 pdftitle={The exponential rate of vanishing for Kronecker coefficients},
 pdfauthor={Zachary Slonim},
 pdfsubject={The probability that a Kronecker coefficient vanishes under the uniform measure}}
\newcommand{\defn}[1]{\emph{\textcolor{darkblue}{#1}}}
\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\Li}{\operatorname{Li}_2}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\Dcal}{\mathcal D}

\newcommand{\HH}{\mathsf H}
\newcommand{\VV}{\mathsf V}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Prob}{\mathbb P}
\makeatletter
\def\th@plain{\thm@notefont{}\itshape}
\def\th@definition{\thm@notefont{}\normalfont}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title[Vanishing Kronecker coefficients]{The exponential rate of vanishing\\
 for Kronecker coefficients}
\author[Zachary Slonim]{Zachary Slonim$^\star$}
\date{December 18, 2026}
\thanks{\thinspace $^\star$Department of Mathematics, UCLA, Los Angeles, CA 90095, USA.
 Email: \texttt{zachslonim@math.ucla.edu}}
\begin{document}
\begin{abstract}
Let $\lambda,\mu,\nu$ be independent uniformly random partitions of $n$.
We give a computer-assisted proof that the Kronecker coefficient
$g(\lambda,\mu,\nu)$ vanishes with probability
$\exp\bigl(-(c+o(1))\sqrt n\bigr)$, where $c\approx1.18$.
We obtain the same rate by counting only triples for which the
first row of $\lambda$ is longer than the size of the intersection
of $\mu$ and $\nu$. We count these triples by solving a variational
problem. For the upper bound on all vanishing triples, we use the
semigroup property to reduce to smaller triples. We also give
polynomially checkable certificates of positivity. The probability
that no certificate exists has the same exponential rate as the
probability of vanishing. Finally, we rule out Cartesian products
as a way to obtain an asymptotically optimal positive counting
rule in the sense of Nwabuisi.
\end{abstract}
\maketitle

\section{Introduction}
\subsection{Historical background}
Write $\Pcal_n$ for the set of partitions of $n$ and put
$p(n):=|\Pcal_n|$. For $\lambda\vdash n$ let $S^\lambda$ be the
corresponding irreducible complex representation of $S_n$. The \defn{Kronecker coefficients} are the
multiplicities in the tensor product
\[
 S^\mu\otimes S^\nu\cong
       \bigoplus_{\lambda\,\vdash\,n}(S^\lambda)^{\oplus g(\lambda,\mu,\nu)}.
\]
Equivalently, $g(\lambda,\mu,\nu)$ is the dimension of the space of
$S_n$-invariants in $S^\lambda\otimes S^\mu\otimes S^\nu$. In particular,
the coefficient is symmetric in its three arguments.
See~\cite[Ch.~I, \S7]{Mac95} for background.

Which irreducible representations occur in $S^\mu\otimes S^\nu$?
Clausen and Meier~\cite[Thm.~1.1]{CM93} and
Dvir~\cite[Thm.~1.6]{Dvi93} independently determined the largest
possible first row of such a constituent. Identifying a partition
with its Young diagram, put
\[
       I(\mu,\nu):=|\mu\cap\nu|=\sum_{r\,\ge\,1}\min(\mu_r,\nu_r),
\]
where we append zeros as necessary. Write $\lambda'$ for the
conjugate of $\lambda$. Their result gives
\begin{equation}\label{eq:dvir}
       \max_{\lambda:\,g(\lambda,\mu,\nu)\,>\,0}\lambda_1=I(\mu,\nu).
\end{equation}
The upper bound has a short proof. By the branching rule,
$S^\lambda$ contains a copy of the trivial representation on
restriction to $S_{\lambda_1}$. Thus, if $S^\lambda$ occurs in the
tensor product, the restrictions of $S^\mu$ and $S^\nu$ to this
subgroup have a common constituent, since all irreducibles are
self-dual. Its diagram has $\lambda_1$ boxes and lies in $\mu\cap\nu$.

For general triples, Ikenmeyer, Mulmuley and Walter~\cite[Thm.~3.8]{IMW17}
proved that deciding positivity is $\mathsf{NP}$-hard even when the
parts are given in unary. Thus deciding vanishing is
$\mathsf{coNP}$-hard. Pak and Panova~\cite[Conj.~10.2]{PP20}
asked how often a Kronecker coefficient is positive. They conjectured
that for three independent uniformly random partitions of $n$,
\[
                  \Prob\{g(\lambda,\mu,\nu)>0\}\longrightarrow1.
\]
Nwabuisi~\cite[Thm.~1.1(ii)]{Nwa26} and Pak and
Slonim~\cite[Thm.~1.1]{PS26} proved the Pak--Panova conjecture.
Each paper gives a combinatorial interpretation of $g$ on a cube
$\mathcal A_n^3$ and proves positivity throughout the cube for large $n$.
Their respective upper bounds on $1-|\mathcal A_n|/p(n)$ are
$\exp(-\Omega(n^{1/6}))$ and $O(1/n)$. The probability of vanishing
is at most three times the corresponding bound, since at least one
partition must lie outside $\mathcal A_n$.

The choice of measure matters. Under Plancherel measure $\lambda$
has probability $(f^\lambda)^2/n!$, where $f^\lambda:=\dim S^\lambda$.
For each fixed $A>0$, the asymptotic formula of~\cite[Thm.~1.1]{Slo26a}
gives positivity for all sufficiently large $n$ whenever
\[
                  \min(f^\lambda,f^\mu,f^\nu)\ge\sqrt{n!}\,e^{-A\sqrt n}.
\]
Each excluded partition has Plancherel probability at most
$e^{-2A\sqrt n}$. Hence the probability of vanishing is at most
$3p(n)e^{-2A\sqrt n}$. For uniform partitions the situation is
different, as even the trivial representation has probability $1/p(n)$.

\subsection{Main results}
From now on $\lambda,\mu,\nu$ are independent and uniform on $\Pcal_n$.
Put $\beta:=\pi/\sqrt6$. The Hardy--Ramanujan formula~\cite{HR18} gives
\begin{equation}\label{eq:hr}
              p(n)\sim\frac{1}{4n\sqrt3}\exp(2\beta\sqrt n).
\end{equation}
Taking $\lambda=(n)$ already gives an exponential lower bound on
the probability of vanishing. Indeed, $S^{(n)}$ is trivial, so
$g((n),\mu,\nu)$ is one if $\mu=\nu$ and zero otherwise. Thus
\[
 \Prob\{g(\lambda,\mu,\nu)=0\}\ge
 \frac{1}{p(n)}\left(1-\frac{1}{p(n)}\right)
       =\exp(-(2\beta+o(1))\sqrt n).
\]
We determine the constant in the exponent.

\begin{theorem}\label{thm:full}
For three independent uniformly random partitions $\lambda,\mu,\nu$ of $n$,
\[
 \Prob\{g(\lambda,\mu,\nu)=0\}
    =\exp\bigl(-(c_{\rm D}+o(1))\sqrt n\bigr),
 \qquad c_{\rm D}=1.1787736812679808\ldots\,.
\]
\end{theorem}

To give an exact expression for $c_{\rm D}$, write
$\Li(z):=\sum_{j\,\ge\,1}z^j/j^2$ for the dilogarithm.
For $\tfrac12<x<1$ put
\[
   a:=-\log x,\qquad b:=-\log(1-x),\qquad
   U:=\frac{\Li(1-x)}{a^2},\qquad V:=\frac{\Li(x)}{b^2}.
\]
All logarithms are natural. Let $x_*$ be the unique solution in
this interval of
\begin{equation}\label{eq:root}
                       (b-a)^2(U-V)=\beta^2 .
\end{equation}
Evaluating $a,b,U,V$ at $x_*$, put
\begin{equation}\label{eq:s}
       s:=\tfrac12(a+b)\sqrt{1+U+V},
       \qquad c_{\rm D}:=6\beta-4s .
\end{equation}

The same constant occurs if we count only triples excluded by
\eqref{eq:dvir}. We call the inequality $\lambda_1>I(\mu,\nu)$
\defn{Dvir's obstruction} and put
\[
   \Dcal_n:=\{(\lambda,\mu,\nu)\in\Pcal_n^3:\lambda_1>I(\mu,\nu)\}.
\]

\begin{theorem}\label{thm:rate}
With $s$ as in~\eqref{eq:s}, we have
\[
 \log|\Dcal_n|=(4s+o(1))\sqrt n,\qquad
 \sum_{\mu,\nu\,\vdash\,n}p\bigl(n-I(\mu,\nu)\bigr)
                \le\exp\bigl((4s+o(1))\sqrt n\bigr).
\]
\end{theorem}

The first assertion supplies the lower bound in Theorem~\ref{thm:full}.
To see why we need the second, fix $\mu,\nu$ and delete the first
row of any $\lambda$ with $\lambda_1>I(\mu,\nu)$. Fewer than
$n-I(\mu,\nu)$ boxes remain. In Proposition~\ref{prop:two-active}
we will need to count arbitrary partitions of this remaining area
even when no single row violates~\eqref{eq:dvir}.

\subsection{How many zeros does the first row explain?}
By~\eqref{eq:hr} and Theorems~\ref{thm:full} and~\ref{thm:rate},
\begin{equation}\label{eq:comparison}
 \Prob\{g(\lambda,\mu,\nu)=0\}
       =\exp(o(\sqrt n))\,\Prob\{\lambda_1>I(\mu,\nu)\}.
\end{equation}
Thus a polynomial-time test certifies a set of zeros with the
same exponential rate as the full set. We can apply the test
in six ways. Indeed, permuting the diagrams and conjugating any
two of them preserves $g$. Since $I(\mu',\nu')=I(\mu,\nu)$, we
obtain the two tests
\[
       \lambda_1>I(\mu,\nu),\qquad \lambda'_1>I(\mu,\nu')
\]
and their cyclic permutations. Let $\mathcal U_n$ be the set
of triples satisfying at least one of these six inequalities.

\begin{corollary}\label{cor:six}
For some $\delta>0$ we have
\[
       |\mathcal U_n|=\big(6+O(e^{-\delta\sqrt n})\big)|\Dcal_n|.
\]
\end{corollary}

We prove this at the end of Section~\ref{sec:field-line}.
Thus any one test detects at most a proportion $1/6+o(1)$
of the zeros. Even all six together can miss zeros.

\begin{example}\label{ex:four}
For $n=4$ we have
\[
 S^{(2,2)}\otimes S^{(2,2)}
      \cong S^{(4)}\oplus S^{(2,2)}\oplus S^{(1^4)}.
\]
Indeed, on the conjugacy classes of cycle types $(1^4),(2,1^2)$,
$(2^2),(3,1),(4)$, respectively, the character of $S^{(2,2)}$
has values $2,0,2,-1,0$. Squaring these values gives the sum of
the three characters on the right. Thus $g((3,1),(2,2),(2,2))=0$.
The two squares have intersection of size four. Each square meets
both $(3,1)$ and its conjugate $(2,1,1)$ in three boxes. Hence
none of the first-row inequalities detects this zero.
\end{example}

Thus deciding vanishing remains $\mathsf{coNP}$-hard even
outside $\mathcal U_n$. Indeed, given any triple, keep it if it
lies outside $\mathcal U_n$ and otherwise replace it by the fixed
triple in Example~\ref{ex:four}. This polynomial-time reduction
preserves the answer. For uniform triples, \eqref{eq:comparison}
leaves open whether the proportion of zeros detected by the six
tests tends to zero.

There is also a consequence for certifying positivity. In
Section~\ref{sec:certificates} we give polynomially checkable
certificates in the unary model. The probability that a triple
has no certificate has the same exponential rate as the probability
of vanishing. We do not know how to find these certificates in
polynomial time.

\subsection{Missing constituents}
For fixed $\mu,\nu$ let $M(\mu,\nu)$ count the distinct irreducibles
missing from $S^\mu\otimes S^\nu$. Theorem~\ref{thm:full} and
\eqref{eq:hr} give
\[
 \mathbb E M(\mu,\nu)
 =p(n)\Prob\{g(\lambda,\mu,\nu)=0\}
 =\big(e^{2\beta-c_{\rm D}}+o(1)\big)^{\sqrt n},
 \qquad e^{2\beta-c_{\rm D}}=4.00012647\ldots\,.
\]
This average includes pairs with unusually small intersection.
For a typical pair, Nwabuisi~\cite[Conj.~8.2]{Nwa26} predicts that the two intersections $\mu\cap\nu$ and $\mu\cap\nu'$
determine, to first order, the largest value of
$n-\max(\lambda_1,\lambda'_1)$ among the missing constituents.
The estimate for the mean leaves this question open.

\subsection{A description by successive ranks}
For a partition $\rho$, let $d(\rho)$ be the side of its Durfee
square, the largest square contained in its diagram. Put
\[
              T(\rho):=\sum_{r\,=\,1}^{d(\rho)}(\rho_r-\rho'_r).
\]
The summands are the \defn{successive ranks} of $\rho$,
see~\cite[p.~32]{BCPS02}. Thus $T(\rho)$ is the number of boxes
above the main diagonal minus the number below it. We can recover
the rate in Theorem~\ref{thm:full} from three independent statistics.

\begin{corollary}\label{cor:ranks}
For independent uniformly random partitions $\lambda,\mu,\nu$ of $n$,
\[
 \Prob\left\{\lambda_1+\frac{T(\mu)+T(\nu)}2>n\right\}
                =\exp\bigl(-(c_{\rm D}+o(1))\sqrt n\bigr).
\]
\end{corollary}

\begin{proof}
Conjugating $\nu$ preserves its distribution and changes the sign
of $T(\nu)$. We may therefore replace the sum by a difference.
The boxes in $\mu\cap\nu$ cancel, so
\[
                  T(\mu)-T(\nu)\le 2\big(n-I(\mu,\nu)\big).
\]
Hence the event with the difference implies Dvir's obstruction.
For the reverse bound, every triple constructed in
Section~\ref{sec:lower} satisfies the stronger inequality with the
difference, by~\eqref{eq:durfee-imbalance}. The result follows
from~\eqref{eq:durfee-lower} and Theorem~\ref{thm:rate}.
\end{proof}

\subsection{A limitation on positive counting rules}
Write $Z(n)$ for the number of ordered triples with $g=0$.
Nwabuisi~\cite[Conj.~8.3]{Nwa26} asks for a polynomial-time
decidable family of positive triples omitting only $o(Z(n))$
positive triples. On this family, $g$ must count witnesses for
a single polynomial-time predicate in the unary model. Since every zero must be omitted, the total
number of omissions would be asymptotic to $Z(n)$.

Nwabuisi gives a lower bound on the number of omissions for a
Cartesian cube and asks how it compares with $Z(n)$
\cite[\S8.7]{Nwa26}. By Theorem~\ref{thm:full} and~\eqref{eq:hr},
\begin{equation}\label{eq:zero-count}
 Z(n)=p(n)^{\gamma+o(1)},\qquad
 \gamma:=3-\frac{c_{\rm D}}{2\beta}=2.54045696\ldots
                 <2+\frac1{\sqrt2}.
\end{equation}
This answers the comparison and rules out even products of three
different families.

\begin{corollary}\label{cor:cartesian}
Suppose $g>0$ throughout $\mathcal A\times\mathcal B\times\mathcal C$,
where $\mathcal A,\mathcal B,\mathcal C\subseteq\Pcal_n$. Then
\[
        p(n)^3-|\mathcal A|\,|\mathcal B|\,|\mathcal C|
                      \ge p(n)^{2+1/\sqrt2-o(1)} .
\]
In particular, no sequence of such products satisfies
Nwabuisi's Conjecture~8.3.
\end{corollary}

\begin{proof}
Apply Nwabuisi's argument to
$\mathcal E:=\mathcal A\cap\mathcal B\cap\mathcal C$.
Let $r:=\lceil n^{3/4}\rceil$. If every $\mu\in\mathcal E$ has
$\mu_1>r$, then $|\mathcal E|\le n p(n-r)=o(p(n))$ by~\eqref{eq:hr}.
Otherwise fix $\mu\in\mathcal E$ with $\mu_1\le r$.
For any $\lambda$ with $\lambda_1>(n+r)/2$ we have
\[
                I(\lambda,\mu)\le n-\lambda_1+r<\lambda_1.
\]
Thus $g(\lambda,\mu,\lambda)=0$ and $\lambda\notin\mathcal E$.
Appending a first row of length $\lfloor(n+r)/2\rfloor+1$ to any
partition of the remaining size gives such a $\lambda$. In either
case~\eqref{eq:hr} gives
\[
                |\Pcal_n\setminus\mathcal E|\ge p(n)^{1/\sqrt2-o(1)} .
\]
One of the three factors omits at least a third of these partitions.
Each omission in that factor excludes $p(n)^2$ triples. Now
apply~\eqref{eq:zero-count}.
\end{proof}

\subsection{Structure of the paper}
We prove Theorem~\ref{thm:rate} in
Sections~\ref{sec:lower}--\ref{sec:field-line}. For the upper bound in
Theorem~\ref{thm:full}, Section~\ref{sec:semigroup} explains how
to remove a positive triple from a vanishing one. The remainder
must also vanish. Section~\ref{sec:families} bounds the number
of distinct remainders.

Sections~\ref{sec:positive}--\ref{sec:simultaneous} construct the
pieces to be removed. In Section~\ref{sec:cost} we count the
possible remainders a second way and complete the proof of
Theorem~\ref{thm:full}, subject to two inequalities for integrals.
Sections~\ref{sec:two-active} and~\ref{sec:three-active} prove
these inequalities with the aid of a finite computation.

\section{A family of triples satisfying Dvir's obstruction}
\label{sec:lower}

\subsection{Two diagrams with the same Durfee square}
Give $\mu$ and $\nu$ the same Durfee square. Put most of the
remaining boxes of $\mu$ to the right of the square and most of
those of $\nu$ below it. The greater the imbalance, the smaller
our upper bound on $I(\mu,\nu)$ and the more freedom we have
in choosing $\lambda$.

Fix $c,A,B>0$ with
\[
               c^2+A+B=1,\qquad 0<A-B<1/2.
\]
Put $d:=\lfloor c\sqrt n\rfloor$, $A_n:=\lfloor An\rfloor$
and $B_n:=n-d^2-A_n$. Choose $\mu$ with Durfee square of side $d$,
$A_n$ boxes to its right and $B_n$ boxes below it. For $\nu$,
interchange $A_n$ and $B_n$. The square contributes zero to $T$, so
\begin{equation}\label{eq:durfee-imbalance}
                T(\mu)=A_n-B_n,\qquad T(\nu)=B_n-A_n.
\end{equation}
Each region outside the square contributes at most $B_n$ boxes to
the intersection. Thus $I(\mu,\nu)\le d^2+2B_n$.

To form $\lambda$, add a first row of length $d^2+2B_n+1$ to any
partition of $A_n-B_n-1$. This gives a partition of $n$ for all
large $n$, since the first row contains more than half the boxes.
Every choice satisfies both
\[
 \lambda_1>I(\mu,\nu)\qquad\text{and}\qquad
 \lambda_1+\tfrac12\big(T(\mu)-T(\nu)\big)=n+1.
\]

Write $p_{\,\le\,d}(m)$ for the number of partitions of $m$ with
largest part at most $d$. By conjugation this also counts partitions
of $m$ with at most $d$ parts. To the right of the square we may
choose any partition with at most $d$ rows, and below it any
partition with at most $d$ columns, independently. Hence
\begin{equation}\label{eq:durfee-count}
 |\Dcal_n|\ \ge\
 p(A_n-B_n-1)\,p_{\,\le\,d}(A_n)^2\,p_{\,\le\,d}(B_n)^2 .
\end{equation}
The same lower bound therefore holds for the number of triples
satisfying $\lambda_1+\tfrac12(T(\mu)-T(\nu))>n$.

\subsection{Counting partitions with bounded parts}
We use the following consequence of Szekeres's formula.

\begin{lemma}\label{lem:field-bounded-parts}
Fix $c,M>0$, put $d:=\lfloor c\sqrt n\rfloor$ and let $M_n$ be
integers with $M_n=Mn+O(\sqrt n)$. Let $w>0$ be the unique solution of
\[
 M=\int_0^c\frac{t}{e^{wt}-1}\,dt .
\]
Then
\[
 \lim_{n\to\infty}\frac{\log p_{\,\le\,d}(M_n)}{\sqrt n}
 = H_c(M),\qquad H_c(M):=2wM-c\log(1-e^{-wc}).
\]
\end{lemma}

\begin{proof}
The integral decreases continuously from infinity to zero.
Apply Szekeres's formula in the form of~\cite[Thm.~1]{Rom05}
with $t_n:=d/\sqrt{M_n}\to t:=c/\sqrt M$. By uniformity, the
limit in the lemma is
\[
 \sqrt M\big(2\alpha-t\log(1-e^{-\alpha t})\big),
 \qquad \alpha^2=\Li(1-e^{-\alpha t}),\quad \alpha>0.
\]
Since
\[
                 \Li(1-e^{-z})=\int_0^z\frac{y}{e^y-1}\,dy
\]
by differentiation, the equation for $\alpha$ gives
$\alpha=w\sqrt M$. Substitution proves the lemma.
\end{proof}

\subsection{Choosing the three areas}
By Lemma~\ref{lem:field-bounded-parts} and~\eqref{eq:hr}, the
exponential rate of the product in~\eqref{eq:durfee-count} is
\[
                2H_c(A)+2H_c(B)+2\beta\sqrt{A-B}.
\]
The first two terms come from the choices of $\mu,\nu$ and the
last from the choices of $\lambda$. We explain how balancing
these terms leads to~\eqref{eq:root}.

Integration by parts gives
\[
        H_c(M)=wM-\int_0^c\log(1-e^{-wt})\,dt .
\]
The derivative of the right side in $w$ vanishes by the equation
defining $w$. Hence $\partial_M H_c=w$ and
$\partial_c H_c=-\log(1-e^{-wc})$. Write $u,v$ for the values of
$w$ at $A,B$, respectively. Vary $A,B$ in opposite directions,
then vary $c$ with $A-B$ fixed, so that $dA=dB=-c\,dc$.
The two conditions for a stationary point are
\[
 v-u=\frac{\beta}{\sqrt{A-B}},\qquad
 -\log\big((1-e^{-uc})(1-e^{-vc})\big)=c(u+v).
\]
The second equation reduces to $e^{-uc}+e^{-vc}=1$.
Since $u<v$, we have $x:=e^{-uc}>1/2$. Then $uc=a$, $vc=b$
in the notation of the introduction, and
\[
 \frac{A}{c^2}=\int_0^1\frac{t}{e^{at}-1}\,dt=U,\qquad
 \frac{B}{c^2}=\int_0^1\frac{t}{e^{bt}-1}\,dt=V .
\]
The first equation now gives~\eqref{eq:root}. As $x$ increases from
$1/2$ to $1$, $U$ increases and $V$ decreases. Thus $(b-a)^2(U-V)$
increases strictly from zero to infinity, proving uniqueness.

From now on we evaluate $a,b,U,V$ at $x=x_*$ and take $c=c_0$,
where
\begin{equation}\label{eq:durfee-parameters}
 \begin{gathered}
 c_0:=(1+U+V)^{-1/2},\qquad A:=c_0^2U,\qquad B:=c_0^2V,\qquad D:=A-B,\\
 u:=a/c_0,\qquad v:=b/c_0,\qquad q:=(v-u)/(v+u).
 \end{gathered}
\end{equation}
By~\eqref{eq:root} and~\eqref{eq:s},
\begin{equation}\label{eq:durfee-relations}
 c_0^2+A+B=1,\qquad u=s(1-q),\qquad v=s(1+q),
 \qquad 2sq\sqrt D=\beta .
\end{equation}
Numerically,
\[
 \begin{aligned}
 x_*&=0.7090190309279\ldots,& c_0&=0.48442083798\ldots,\\
 A&=0.62598657\ldots,& B&=0.13934987998\ldots,\\
 q&=0.56426840289\ldots,& s&=1.6291313249258\ldots .
 \end{aligned}
\]
In particular $0<D<1/2$, as required. We give rigorous bounds in
Section~\ref{sec:field-constants}.

Since $e^{-a}+e^{-b}=1$, we have
\[
 2H_{c_0}(A)+2H_{c_0}(B)=4uA+4vB+2c_0(a+b)=4s-4sqD .
\]
The remaining term $2\beta\sqrt D=4sqD$ cancels the last summand.
Thus~\eqref{eq:durfee-count} gives
\begin{equation}\label{eq:durfee-lower}
 \liminf_{n\to\infty}\frac{\log|\Dcal_n|}{\sqrt n}\ge 4s .
\end{equation}
We next prove that allowing arbitrary pairs of diagrams cannot
improve this rate.

\section{An upper bound in terms of an integral}
\label{sec:field}

\subsection{The intersection of two diagrams}
Fix $\mu,\nu\vdash n$ and put $m:=n-I(\mu,\nu)$. For any
$(\lambda,\mu,\nu)\in\Dcal_n$, deleting the first row of $\lambda$
leaves a partition of size less than $m$. Hence
\[
 |\Dcal_n|\le (n+1)W_n,\qquad
 W_n:=\sum_{\mu,\nu\,\vdash\,n}p\big(n-I(\mu,\nu)\big).
\]
Here we used that $p(k)\le p(m)$ for $k\le m$, by adding parts of
size one. To bound $W_n$, we first replace $\log p(m)$ by an affine
function of $m$. The construction in Section~\ref{sec:lower} suggests
taking the tangent to $2\beta\sqrt m$ at $m=Dn$, the asymptotic
size of $\lambda$ after removing its first row. By~\eqref{eq:hr}
and~\eqref{eq:durfee-relations}, uniformly for $0\le m\le n$,
\begin{equation}\label{eq:field-tangent}
 \log p(m)\le 2\beta\sqrt m+O(\log(n+1))
 \le \frac{\beta^2\sqrt n}{2sq}
       +\frac{2sq\,m}{\sqrt n}+O(\log(n+1)).
\end{equation}
To sum over $\mu,\nu$, we encode each partition by a set of
half-integers. Start with the $n$ sites $-i+1/2$, $1\le i\le n$.
For $\mu$ move the $i$th site $\mu_i$ steps to the right, appending
zeros to $\mu$ as needed. The sites stay distinct and in order.
For $j\in(\mathbb Z+1/2)\cap(-n,n)$ let $X_j$ and $Y_j$ indicate
whether $j$ is occupied for $\mu$ and $\nu$, respectively. With
$O_j:=\mathbf 1_{\{j\,<\,0\}}$ denoting the initial occupation, we have
\begin{equation}\label{eq:field-constraints}
 \sum_j(X_j-O_j)=0,\qquad \sum_j j(X_j-O_j)=n
\end{equation}
and similarly for $Y$. Let $K_n(t):=\sum_{j\,<\,t}(X_j-Y_j)$ be the
difference in the numbers of sites to the left of $t$. Then
\begin{equation}\label{eq:field-intersection}
 \int_{-n}^n |K_n(t)|\,dt=\sum_{i\,=\,1}^n|\mu_i-\nu_i|=2m .
\end{equation}
Indeed, join the $i$th site of $\mu$ to the $i$th site of $\nu$
for each $i$. Since both lists are ordered, all segments crossing
$t$ cross in the same direction. Hence $|K_n(t)|$ counts these
segments for almost every $t$. Integrating gives their total length,
which is the size of the symmetric difference of the diagrams.

\subsection{The choice of signs}
For a fixed sign function $\epsilon$, the integral of $\epsilon K_n$
is linear in the indicators $X_j,Y_j$. We show that just
$\exp(o(\sqrt n))$ such functions suffice to approximate
$\int|K_n|$ to within $o(n)$ for all pairs of diagrams.

Start with $L:=\lceil\sqrt n\rceil$. Divide $[0,L]$ and
$[L,\min(2L,n)]$ into $O(\log n)$ intervals with integer endpoints
and lengths at most $\lceil L/\log n\rceil$. Double $L$ and repeat
on each successive block $[L,\min(2L,n)]$ until we reach $n$.
Reflect the subdivision about zero. There are $O(\log^2 n)$
intervals in all.

On each interval $I$ choose $\epsilon$ to be the sign of
$\int_I K_n$, taking $+1$ if the integral vanishes. Subtracting
the average of $K_n$ on $I$ gives
\[
 \int_I|K_n|-\left|\int_I K_n\right|
 \le |I|\sum_{j\,\in\,I}|X_j-Y_j|,
\]
since the sum bounds the oscillation of $K_n$ on $I$. Thus the
total loss is
\[
 O\left(\frac1{\log n}\sum_j(\sqrt n+|j|)|X_j-Y_j|\right)
 = O(n/\log n).
\]
In fact, $j(X_j-O_j)=|j|\,|X_j-O_j|$, so the part weighted by
$|j|$ is at most $2n$ by~\eqref{eq:field-constraints}. For
$|j|\le\sqrt n$ there are only $O(\sqrt n)$ sites, and elsewhere
$\sqrt n<|j|$.

Let $R_n:=s\sqrt n$ and $x_j:=sj/\sqrt n$. For each sign function
let $r$ be the continuous piecewise linear function on $[-R_n,R_n]$
with $r(0):=0$ and $r'(st/\sqrt n):=-q\epsilon(t)$ in the interiors
of the intervals. By summation by parts and~\eqref{eq:field-intersection},
for the signs chosen above we have
\begin{equation}\label{eq:field-signs}
 \sum_j r(x_j)(X_j-Y_j)
 =\frac{sq}{\sqrt n}\int_{-n}^n\epsilon(t)K_n(t)\,dt
 =\frac{2sq\,m}{\sqrt n}+o(\sqrt n).
\end{equation}
The error is uniform over all pairs of diagrams.

\subsection{Summing over the sites}
The constraints~\eqref{eq:field-constraints} let us add any affine
function to $r$ without changing the sum in~\eqref{eq:field-signs}.
We use this freedom to minimize the bound obtained by summing over
the sites independently. Define
\[
 C(x,z):=\log\big(2(\cosh x+\cosh z)\big).
\]
For $R>0$ and a Lipschitz function $r$ on $[-R,R]$ put
\begin{equation}\label{eq:field-functional}
 \mathcal J_R(r):=\inf_{d,\ell\,\in\,\mathbb R}
   \int_{-R}^R\big(C(x,r(x)+dx+\ell)-|x|\big)\,dx,\qquad
 J_R:=\sup_{\operatorname{Lip}(r)\,\le\,q}\mathcal J_R(r),
\end{equation}
where the supremum is over all functions with Lipschitz constant
at most $q$.

\begin{lemma}\label{lem:field-bound}
For $R_n=s\sqrt n$ we have
\begin{equation}\label{eq:field-bound}
 \frac{\log W_n}{\sqrt n}\le
 2s+\frac{\beta^2}{2sq}+\frac{J_{R_n}}s+o(1).
\end{equation}
\end{lemma}

\begin{proof}
Group the pairs $(\mu,\nu)$ by the signs in~\eqref{eq:field-signs}.
Fix one group and put $\phi(x):=r(x)+dx+\ell$ for any $d,\ell\in\mathbb R$.
By~\eqref{eq:field-constraints},
\[
 \sum_j r(x_j)(X_j-Y_j)
 =2s\sqrt n+\sum_j\big(\phi(x_j)(X_j-Y_j)-x_j(X_j+Y_j-2O_j)\big).
\]
Exponentiate and sum over all pairs in the group. Dropping the
constraints and allowing all four choices of $(X_j,Y_j)$ at each
site can only increase the sum. The factor for site $j$ is
\[
 \sum_{X,Y\,\in\,\{0,1\}}
 \exp\big(\phi(x_j)(X-Y)-x_j(X+Y-2O_j)\big)
 =\exp\big(C(x_j,\phi(x_j))-|x_j|\big).
\]

The function $C$ is jointly convex, since it is the logarithm of
a sum of exponentials of linear functions. Each $x_j$ is the
midpoint of a scaled unit interval on which both $\phi(x)$ and
$|x|$ are affine. Jensen's inequality gives
\[
 \sum_j\big(C(x_j,\phi(x_j))-|x_j|\big)
 \le \frac{\sqrt n}s\int_{-R_n}^{R_n}\big(C(x,\phi(x))-|x|\big)\,dx .
\]
Minimize over $d,\ell$ and use $\operatorname{Lip}(r)\le q$.
Equations~\eqref{eq:field-tangent} and~\eqref{eq:field-signs}
now give~\eqref{eq:field-bound}, since there are only
$\exp(o(\sqrt n))$ sign functions and the error terms are independent
of $d,\ell$.
\end{proof}

\section{The maximizing function changes slope only once}
\label{sec:switch}

The functions in~\eqref{eq:field-signs} can have many changes
of slope. Even after allowing all Lipschitz functions
in~\eqref{eq:field-functional}, a single change of slope suffices.

\begin{proposition}\label{prop:field-switch}
Let $R>0$ and $0<q<1$. There exists $t\in(-R,R)$ such that
\[
 J_R=\mathcal J_R\big(-q|x-t|\big).
\]
\end{proposition}

\subsection{The slopes of a maximizer}
The first derivative will determine the slopes of a maximizer.
We will then use the second derivative to rule out two or more
changes of slope. Throughout this section all unmarked integrals
are over $[-R,R]$.

We may impose $r(0)=0$, since $\mathcal J_R$ is unchanged by adding
a constant. The resulting family is compact in the uniform norm.
Moreover
\[
             C_z(x,z)=\frac{\sinh z}{\cosh x+\cosh z}
\]
has absolute value at most one, so $\mathcal J_R$ is continuous.
Thus a maximizer $r$ exists.

For any fixed $r$ the minimizing pair $d,\ell$ exists and is unique.
Indeed $C(x,z)\ge |z|$, so the integral tends to infinity with
$|d|+|\ell|$. Since $C_{zz}>0$, the Hessian in $d,\ell$ is positive
definite. Its quadratic form integrates the square of an affine
function against a strictly positive weight. By the implicit
function theorem the minimizer varies smoothly under smooth
perturbations of the integral.

Fix a maximizer $r$ and its minimizing pair $d,\ell$. Put
\[
 \phi(x):=r(x)+dx+\ell,\qquad f(x):=C_z(x,\phi(x)),\qquad
 w(x):=C_{zz}(x,\phi(x)),\qquad K(x):=\int_{-R}^x f(y)\,dy .
\]
Differentiating in $\ell$ and $d$ and integrating by parts gives
\begin{equation}\label{eq:field-moments}
 \int f=\int xf=0,\qquad\text{hence}\qquad
 K(-R)=K(R)=0,\qquad \int K=0.
\end{equation}
The function $\phi$ cannot vanish identically. Indeed $C(x,z)$ is
minimized at $z=0$, and any nonaffine $r$ gives a strictly larger
integral even after minimization over $d,\ell$. Since $f$ has the sign
of $\phi$, it must change sign at least twice. Otherwise either
$f$ or $(x-t)f(x)$ for some $t$ would have constant sign, contrary
to~\eqref{eq:field-moments}. In particular $|d|<q$, since otherwise
$\phi$ would be monotone.

For every admissible $\widetilde r$, differentiate $\mathcal J_R$
along the segment from $r$ to $\widetilde r$. The derivatives of
the minimizing parameters contribute zero by~\eqref{eq:field-moments}.
By maximality and integration by parts,
\[
 0\ge \int f(\widetilde r-r)=-\int K(\widetilde r'-r').
\]
Choose $\widetilde r'=-q\operatorname{sgn}K$. Then
$-K(\widetilde r'-r')\ge0$ almost everywhere, so equality holds and
\begin{equation}\label{eq:field-slopes}
 r'=-q\operatorname{sgn}K\qquad\text{almost everywhere on }\{K\ne0\}.
\end{equation}

It remains to control the zeros of $K$. We claim that all are
simple. To see this, consider the nonnegative absolutely continuous
function
\[
 E(x):=C(x,\phi(x))-C(x,0)+q|K(x)|-dK(x).
\]
The terms involving $\phi'$ and $K'$ in $E'$ cancel
by~\eqref{eq:field-slopes}, since $K'=f$. On the zero set of $K$,
$K'=f=0$ almost everywhere. Thus, almost everywhere,
\[
 |E'|=|C_x(x,\phi(x))-C_x(x,0)|
       \le C(x,\phi(x))-C(x,0)\le E ,
\]
where we integrated $|C_{xz}|\le|C_z|$ in $z$. If $K$ and $K'$
both vanished at a point, then so would $\phi$ and hence $E$.
The differential inequality would force $E$ to vanish everywhere.
This contradicts $\phi\not\equiv0$.

The zeros of $K$ are therefore finite in number by compactness.
There is at least one interior zero by~\eqref{eq:field-moments}.
By~\eqref{eq:field-slopes}, the interior zeros are exactly the
points where $r$ changes slope.

\subsection{An inequality between consecutive zeros}
Moving the points where $r$ changes slope produces two terms in
the second derivative. One involves $w$ on the linear pieces and
the other involves $f$ at their endpoints. We will use the following
comparison.

\begin{lemma}\label{lem:field-curvature}
Let $\alpha,\gamma$ be consecutive zeros of $K$ and let $p$
be the slope of $\phi$ on $I:=(\alpha,\gamma)$. Then
\begin{equation}\label{eq:field-curvature}
 \int_I w>\frac{|f(\alpha)|+|f(\gamma)|}{|p|}.
\end{equation}
\end{lemma}

\begin{proof}
Negating $\phi$ if necessary, suppose $p>0$. Since $\int_I f=0$,
the function $f$ changes sign from negative to positive on $I$.
As $f'=pw+C_{xz}(x,\phi(x))$, it suffices to show that
$\int_I C_{xz}(x,\phi(x))\,dx<0$.

Put
\[
 A_1(x):=\tanh\big((x+\phi(x))/2\big),\qquad
 A_2(x):=\tanh\big((x-\phi(x))/2\big).
\]
Then $f=(A_1-A_2)/2$ and $C_{xz}(x,\phi(x))=(A_2^2-A_1^2)/4$.
Thus $A_1,A_2$ have the same integral and we must compare the
integrals of their squares.

If $p>1$, reflect $A_2$ about the midpoint of $I$. This preserves
both its integral and the integral of its square. Now both functions
are nondecreasing. The affine arguments of their hyperbolic tangents
have slopes $(1+p)/2>|1-p|/2$, so the graphs cross at most once.
Since the integrals agree, $A_1-A_2$ changes sign from negative to
positive at some $t\in I$. Writing $S:=A_1+A_2$, which is strictly
increasing, we get
\[
   \int_I(A_1^2-A_2^2)=\int_I(A_1-A_2)(S-S(t))>0 .
\]
\end{proof}

\subsection{Moving the points of slope change}
\begin{proof}[Proof of Proposition~\ref{prop:field-switch}]
Suppose there are at least two changes of slope. We will move
these points so that the minimizing $d,\ell$ stay fixed to first
order. Choose a step function $h$, constant on each interval
between consecutive zeros of $K$ and nonzero on at least one, with
\[
 \int wh=\int xwh=0.
\]
This is possible because there are at least three intervals and
only two linear conditions.
At each interior zero $t_i$ write
\[
 \Delta h_i:=h(t_i+)-h(t_i-),\qquad
 \Delta p_i:=r'(t_i+)-r'(t_i-),\qquad
 v_i:=-\Delta h_i/\Delta p_i.
\]
Moving $t_i$ to $t_i+zv_i$ with slopes fixed changes the function
to its right by $-zv_i\Delta p_i=z\Delta h_i$, away from the moving
point. More precisely, writing $y_+:=\max(y,0)$, put
\[
 r_z(x):=r(x)+zh(-R+)+\sum_i \Delta p_i
          \big((x-t_i-zv_i)_+-(x-t_i)_+\big).
\]
For small $|z|$ the points remain in order and $r_z$ is admissible.
Its derivative in $z$ at zero is $h(x)$ away from the $t_i$.

Splitting the integral at the moving points gives a smooth function
of $z,d,\ell$. At $z=0$ its mixed derivatives in $z$ and $d,\ell$ are
$\int xwh$ and $\int wh$, both zero. Differentiating the two
stationarity equations and using the positive definite Hessian
shows that $d'(0)=\ell'(0)=0$. Thus we may compute the second derivative
with $d,\ell$ fixed.

In the first derivative the boundary terms cancel by continuity.
In the second derivative the boundary term at $t_i$ is
$-v_i f(t_i)\Delta h_i=f(t_i)\Delta p_i v_i^2$. We obtain
\begin{equation}\label{eq:field-second}
 \left.\frac{d^2}{dz^2}\mathcal J_R(r_z)\right|_{z\,=\,0}
 =\int wh^2+\sum_i f(t_i)\Delta p_i v_i^2
 =\int wh^2-\sum_i |f(t_i)|\,\frac{(\Delta h_i)^2}{2q},
\end{equation}
since $\Delta p_i=-2q\operatorname{sgn}f(t_i)$
by~\eqref{eq:field-slopes}.

At each $t_i$ the adjacent slopes $p_-,p_+$ of $\phi$ have
opposite signs and $|p_-|+|p_+|=2q$. Cauchy--Schwarz gives
\[
 \frac{(\Delta h_i)^2}{2q}
 \le\frac{h(t_i-)^2}{|p_-|}+\frac{h(t_i+)^2}{|p_+|}.
\]
Multiply by $|f(t_i)|$ and sum over $i$. By~\eqref{eq:field-curvature},
the contribution from each interval on which $h$ is nonzero is
strictly less than the integral of $wh^2$ on that interval. Thus
\eqref{eq:field-second} is strictly positive, contradicting maximality.
There is exactly one change of slope, so $r(x)$ is $-q|x-t|$
up to an additive constant and a change of sign. Both operations
preserve $\mathcal J_R$.
\end{proof}

\section{The maximum on the real line}
\label{sec:field-line}

\subsection{The value at the origin}
We return to the value of $q$ in~\eqref{eq:durfee-parameters}.
The only remaining choice in Proposition~\ref{prop:field-switch}
is where the slope changes. To bound the maximum uniformly in $R$,
extend the integral to the real line. For $t\in\mathbb R$ put
\[
 J(t):=\min_{d,\ell}\int_{\mathbb R}
   \big(C(x,-q|x-t|+dx+\ell)-|x|\big)\,dx .
\]
The identity
\begin{equation}\label{eq:field-log}
 C(x,z)-|x|=\log(1+e^{-|x|+z})+\log(1+e^{-|x|-z})
\end{equation}
shows that the integrand is nonnegative. Thus by
Proposition~\ref{prop:field-switch},
\begin{equation}\label{eq:field-line}
 J_R\le \sup_{t\,\in\,\mathbb R}J(t)\qquad\text{for every }R>0 .
\end{equation}
We will show that $J(t)$ is largest at $t=0$.

By~\eqref{eq:field-log} the integral is finite precisely when
$q+|d|<1$. For fixed $t$ the integral over $[-1,1]$ tends to
infinity as $|\ell|\to\infty$. With $\ell$ bounded, one of the tails
has integral tending to infinity as $q+|d|\to1$ from below. Hence
the minimum exists and is unique by strict convexity. After
splitting the integral at $t$ we may differentiate in the parameters,
since the tails decay exponentially, locally uniformly for
$q+|d|<1$. As in Section~\ref{sec:switch}, the minimizing pair
depends smoothly on $t$.

At $t=0$ symmetry gives $d=0$. Put $T_0:=(a+b)/2=sc_0$.
By~\eqref{eq:field-log}, stationarity in $\ell$ reduces to
\[
 \frac{\log(1+\exp(-\ell))}{1-q}
   =\frac{\log(1+\exp(\ell))}{1+q}.
\]
For $\ell=b-a=2qT_0$ the numerators are $a,b$, respectively, so both
sides equal $T_0$. To evaluate the integral, use the identity
\[
 \int_0^\infty\log\big(1+(e^z-1)e^{-y}\big)\,dy
 =\Li(1-e^{-z})+z^2/2\qquad (z>0),
\]
which follows by differentiation in $z$. Applying it with $z=a,b$
to the two terms of~\eqref{eq:field-log} gives
\begin{equation}\label{eq:field-origin}
 \frac{J(0)}s
 =2\left(\frac{\Li(1-x_*)+a^2/2}{u}
     +\frac{\Li(x_*)+b^2/2}{v}\right)
 =2uA+2vB+c_0(a+b)=2s-2sqD.
\end{equation}

\subsection{Existence of a maximum}
We use $0.563<q<0.566$ and $s>1.62$, verified in
Section~\ref{sec:field-constants}. For $t>0$, take $\ell:=qt$ and
$d:=-(1-q)+\eta$ for a small fixed $\eta>0$. Then
$-q|x-t|+dx+\ell$ vanishes at zero and both slopes have absolute value
at most $1-\eta$. By~\eqref{eq:field-log} the integrand is bounded by
$2e^{-\eta|x|}$. As $t\to\infty$ the piecewise linear function
converges pointwise to $(2q-1+\eta)x$. By dominated convergence,
the identity $\int_0^\infty\log(1+e^{-y})\,dy=\beta^2/2$ and
symmetry in $t$, we obtain, on letting $\eta\downarrow0$,
\[
 \limsup_{|t|\to\infty}J(t)\le
 \frac{2\beta^2}{1-(2q-1)^2}<3.4<J(0).
\]
Here we used $J(0)=2s^2-\beta^2/(2q)$ by~\eqref{eq:field-origin}.
Since $J$ is continuous, it attains its maximum.

Let $t$ be a maximizing point, $d,\ell$ its minimizing parameters and
$\phi(x):=-q|x-t|+dx+\ell$. Stationarity in $\ell,d,t$ gives, respectively,
\[
 \int_{\mathbb R}C_z(x,\phi(x))\,dx=0,\qquad
 \int_{\mathbb R}x C_z(x,\phi(x))\,dx=0,\qquad
 \int_{-\infty}^t C_z(x,\phi(x))\,dx=0.
\]
For the last equality, the derivative of $-q|x-t|$ in $t$ is
$-q$ on the left and $q$ on the right. Thus the integrals of $C_z$
on the two half-lines are equal and sum to zero. In particular
\[
 K(x):=\int_{-\infty}^x C_z(y,\phi(y))\,dy
\]
vanishes at $t$ and at both infinities. Integration by parts gives
$\int_{\mathbb R}K=0$. The next lemma shows that these conditions
force $t=0$.

\subsection{Centering the maximum}
\label{sec:single-switch}

\begin{lemma}\label{lem:single-switch}
Let $0.563\le q\le0.566$, $|d|<1-q$ and
$\phi(x):=-q|x-t|+dx+\ell$. Suppose $K'(x)=C_z(x,\phi(x))$,
$K(-\infty)=K(t)=K(\infty)=0$ and $\int_{\mathbb R}K=0$.
Then $t=d=0$ and $\ell=2qT_0$, where
$e^{-(1+q)T_0}+e^{-(1-q)T_0}=1$.
\end{lemma}

\begin{proof}
Put $p:=q+d$ and $r:=q-d$. Since $|d|<1-q<q$, the slopes of
$\phi$ are $p$ and $-r$, with $0<p,r<1$. On each side of $t$
the function $\phi$ must change sign, since $K'$ has its sign and
integral zero there. Thus $K<0$ to the left of $t$ and $K>0$ to
the right. We compare the two areas separated by $t$.

Write $L(y):=\log(1+e^y)$. Then
$C_z(x,z)=L'(x+z)-L'(x-z)$. Integrating from the two infinite
endpoints gives
\[
 K(x)=\begin{cases}
 \displaystyle\frac{L(x+\phi(x))}{1+p}-\frac{L(x-\phi(x))}{1-p},
       &x\le t,\\[6pt]
 \displaystyle\frac{L(-x-\phi(x))}{1-r}-\frac{L(-x+\phi(x))}{1+r},
       &x\ge t.
 \end{cases}
\]
Since $K(t)=0$, at $t$ the two quotients in the first line have
a common value $T_1$, and those in the second a common value $T_2$.
The identities $L(y)-L(-y)=y$ and $e^{-L(y)}+e^{-L(-y)}=1$ give
\[
 t=T_1-T_2,\qquad \phi(t)=pT_1+rT_2,\qquad
 \begin{cases}
 e^{-(1+p)T_1}+e^{-(1-r)T_2}=1,\\
 e^{-(1-p)T_1}+e^{-(1+r)T_2}=1 .
 \end{cases}
\]
Set $\alpha:=pT_1$, $\gamma:=rT_2$. Solving the last two equations
for $e^{-T_1}$ and $e^{-T_2}$ gives
\begin{equation}\label{eq:field-times}
 T_1=\log\frac{\sinh(\alpha+\gamma)}{\sinh\gamma},\qquad
 T_2=\log\frac{\sinh(\alpha+\gamma)}{\sinh\alpha}.
\end{equation}

For $T>0$ and $0<p<1$ define
\[
 \Delta(T,p):=\int_0^T y
     \left(\frac{1}{e^{(1-p)y}-1}-\frac{1}{e^{(1+p)y}-1}\right)dy.
\]
We claim that
\[
 \int_{-\infty}^t K(x)\,dx=-\Delta(T_1,p),\qquad
 \int_t^\infty K(x)\,dx=\Delta(T_2,r).
\]
Indeed, in each quotient $L(v)/h$ substitute $y:=L(v)/h$.
Going from the infinite endpoint to $t$, we have $|dv|=h|dx|$
and $L'(v)=1-e^{-hy}$. Thus each quotient on side $i$ contributes
\[
    \int_0^{T_i}\frac{y}{1-e^{-hy}}\,dy
       =\frac{T_i^2}{2}+\int_0^{T_i}\frac{y}{e^{hy}-1}\,dy .
\]
The first terms cancel on taking the difference.

Since $p+r=2q$ and $\int_{\mathbb R}K=0$, it now suffices to prove
\begin{equation}\label{eq:field-comparison}
 \alpha>\gamma,\quad 1.126\le p+r\le1.132
 \quad\Longrightarrow\quad
 \Delta(T_1,p)>\Delta(T_2,r).
\end{equation}
Indeed, interchanging $\alpha$ and $\gamma$ gives the reverse
inequality when $\alpha<\gamma$. Thus $\alpha=\gamma$, whence
$T_1=T_2$, $p=r=q$ and $t=d=0$. Taking $T_0:=T_1=T_2$
gives the assertion about $\ell$.

\smallskip
\noindent\emph{Bounds for the two integrals.}
By~\eqref{eq:field-times},
\begin{equation}\label{eq:field-coth}
 \frac1p=\int_0^1\coth(\gamma+\alpha y)\,dy,\qquad
 \frac1r=\int_0^1\coth(\alpha+\gamma y)\,dy .
\end{equation}
Since $\coth$ is decreasing, $p,r$ increase in each argument.
When $\alpha=\gamma=0.44$
both slopes are below $0.563$, and when $\alpha=\gamma=0.45$
both are above $0.566$. Under the hypotheses of
\eqref{eq:field-comparison} we must therefore have $\alpha>0.44$
and $\gamma<0.45$.

Differentiating $1/(e^{hy}-1)$ in $h$ gives
\[
 \Delta(T,p)=\int_{1-p}^{1+p}\int_0^T
       \frac{y^2}{4\sinh^2(hy/2)}\,dy\,dh.
\]
The integrand lies between $h^{-2}-y^2/12$ and $h^{-2}$. For the
lower bound use $(1-z^2/3)\sinh^2 z\le z^2$, which follows by
comparing successive coefficients in the series for $\sinh^2 z$.
Writing $E(T,p):=2pT/(1-p^2)-\Delta(T,p)$, we obtain
\[
 0\le E_T\le pT^2/6,\qquad 0\le E_p\le T^3/18.
\]
In particular, for every $0<h\le T_1$,
\begin{equation}\label{eq:field-delta-bounds}
 \Delta(T_1,p)\ge 2ph\left(\frac1{1-p^2}-\frac{h^2}{36}\right),
 \qquad
 \Delta(T_2,r)\le\frac{2\gamma}{1-r^2}.
\end{equation}

\smallskip
\noindent\emph{Near the diagonal.}
Suppose $0.42\le\alpha,\gamma\le0.47$. Here $0.53<p,r<0.59$,
$T_1,T_2<0.9$ and
\[
 0<\partial_\alpha T_1=\coth(\alpha+\gamma)<1.47,\qquad
 0<-\partial_\alpha T_2=\coth\alpha-\coth(\alpha+\gamma)<1.17.
\]
Differentiating with $\gamma$ fixed gives
\begin{align*}
 \partial_\alpha\Delta(T_1,p)
 &\ge\frac2{1-p^2}
     -\frac{T_1^2+2\alpha T_1\partial_\alpha T_1}{18}>2.6,\\
 \partial_\alpha\Delta(T_2,r)
 &\le(-\partial_\alpha T_2)
       \left(\frac{4r^3}{(1-r^2)^2}+\frac{rT_2^2}6\right)<2.4 .
\end{align*}
For the first inequality use $\partial_\alpha p>0$ in the main
term $2\alpha/(1-p^2)$. In the error term the derivative bounds
above give
\[
 \partial_\alpha E(T_1,p)\le
 \tfrac1{18}\partial_\alpha(pT_1^3)
 =\tfrac1{18}\partial_\alpha(\alpha T_1^2).
\]
For the second inequality use $\partial_\alpha r=-r(\partial_\alpha T_2)/T_2$
and $-E_p(T_2,r)\partial_\alpha r\le0$. The two integrals agree when
$\alpha=\gamma$. This proves~\eqref{eq:field-comparison} on the square.

\smallskip
\noindent\emph{Large $\alpha$.}
For $\alpha\ge2$, equation~\eqref{eq:field-coth} gives
$\tanh\alpha\le r\le\tanh(\alpha+\gamma)$, so $0.126<p<0.17$.
Hence $T_1>\alpha/0.17$, while~\eqref{eq:field-times} gives
$T_1\le\alpha+\gamma-\log(2\gamma)$. It follows that
$2\gamma\le\exp(\gamma-4.8\alpha)$. By~\eqref{eq:field-delta-bounds}
with $h=1$,
\[
 \Delta(T_2,r)\le2\gamma\cosh^2(\alpha+\gamma)
     \le e^{1.35-2.8\alpha}<0.02,\qquad
 \Delta(T_1,p)>0.24 .
\]

\smallskip
\noindent\emph{The remaining rectangle.}
It remains to check~\eqref{eq:field-comparison} on
$[0.44,2]\times[0,0.45]$ outside the diagonal square.
We give the complete subdivision test, using rational arithmetic.

First, to bound $\coth y$ for $0<2y\le5$, put
\[
 P:=\sum_{j\,=\,0}^{24}\frac{(2y)^j}{j!},\qquad
 Q:=P+\frac{2\cdot5^{25}}{25!}.
\]
The omitted terms decrease by a factor of at least two, so
$P\le e^{2y}\le Q$. Thus
\[
        \frac{Q+1}{Q-1}\le\coth y\le\frac{P+1}{P-1}.
\]
For each integral in~\eqref{eq:field-coth}, use eight equal
subintervals. By convexity of $\coth$, the midpoint sum using
the lower bounds is a lower bound and the trapezoidal sum using
the upper bounds is an upper bound. Take reciprocals in reverse
order to bound the slopes. At $\gamma=0$ use $p=0$ and
$r=\tanh\alpha$ by continuity. The same bounds on $\coth$ and
the exponential verify the numerical estimates for the diagonal
square and $\alpha\ge2$ above.

Start with the whole rectangle at depth zero. For each rectangle
$[\alpha_0,\alpha_1]\times[\gamma_0,\gamma_1]$, proceed as follows.
\begin{enumerate}
\item Discard the rectangle if it lies in $[0.42,0.47]^2$.
\item Compute lower bounds $p_-,r_-$ at $(\alpha_0,\gamma_0)$
and upper bounds $p_+,r_+$ at $(\alpha_1,\gamma_1)$ by the rules
above. By monotonicity these hold on the whole rectangle. Discard
it if $[p_-+r_-,p_++r_+]$ is disjoint from $[1.126,1.132]$.
\item Put
\[
 p_*:=\max(p_-,1.126-r_+),\qquad h:=\min(2,\alpha_0/p_+).
\]
Discard the rectangle if
\[
 2p_*h\left(\frac1{1-p_*^2}-\frac{h^2}{36}\right)
 >\frac{2\gamma_1}{1-r_+^2}.
\]
Indeed $p_*\le p$ and $h\le T_1$ under the hypotheses
of~\eqref{eq:field-comparison}. The left side increases with $p_*$
for $h\le2$, so~\eqref{eq:field-delta-bounds} gives the claim.
\item Otherwise bisect both sides and repeat on the four children.
\end{enumerate}
At depths zero through seven the numbers of rectangles tested are
\[
                  1,\ 4,\ 12,\ 24,\ 32,\ 24,\ 36,\ 16 .
\]
All rectangles at depth seven are discarded, completing the
verification in $149$ rectangles.
\end{proof}

\subsection{Bounds for the parameters}
\label{sec:field-constants}
For completeness we give the rational bounds used to evaluate
the parameters. We obtain
\begin{align*}
 0.7090190309279040708&<x_*<0.7090190309279040709,\\
 0.56426840289034792&<q<0.56426840289034794.
\end{align*}
At each proposed endpoint for $x_*$, use
\[
  \sum_{j\,=\,1}^{200}\frac{z^j}{j^i}\le
  \sum_{j\,\ge\,1}\frac{z^j}{j^i}\le
  \sum_{j\,=\,1}^{200}\frac{z^j}{j^i}+\frac{z^{201}}{1-z},
  \qquad z=x,1-x,\quad i=1,2 .
\]
These bounds enclose $a,b$ and the two dilogarithms. Use Euler's
reflection identity $\beta^2=\Li(x)+\Li(1-x)+ab$, which follows by
differentiation and evaluation at $x=0$ by continuity. Rounding
the series bounds outwards to multiples of $10^{-25}$, substitution
gives $(b-a)^2(U-V)-\beta^2<0$ at the lower endpoint and $>0$ at
the upper. Since $q=(b-a)/(b+a)$ increases with $x$, the same
endpoint bounds give the interval for $q$.

Finally use the resulting intervals for $a,b,\Li(x),\Li(1-x)$
in~\eqref{eq:s} and~\eqref{eq:durfee-parameters}, bounding square
roots outwards to multiples of $10^{-25}$ by integer square roots.
This gives
\[
 0<D<1/2,\qquad 4s>6.516525,\qquad
 1.17877368126798080<c_{\rm D}<1.17877368126798082 .
\]

\begin{proof}[Proof of Theorem~\ref{thm:rate}]
By Lemma~\ref{lem:single-switch}, $J$ attains its maximum at zero.
Combining~\eqref{eq:field-bound}, \eqref{eq:field-line}
and~\eqref{eq:field-origin} gives
\[
 \limsup_{n\to\infty}\frac{\log W_n}{\sqrt n}
 \le 2s+\frac{\beta^2}{2sq}+2s-2sqD=4s ,
\]
where the last equality follows from~\eqref{eq:durfee-relations}.
Together with $|\Dcal_n|\le(n+1)W_n$ and~\eqref{eq:durfee-lower}
this proves both assertions.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:six}]
We show that almost every triple in $\Dcal_n$ has
$\lambda_1>(n+1)/2$. Indeed, otherwise
$m=n-I(\mu,\nu)\ge(n-1)/2$. The gap between the tangent
in~\eqref{eq:field-tangent} and $2\beta\sqrt m$ is
\[
                 2sq\sqrt n\,(\sqrt{m/n}-\sqrt D)^2 .
\]
Since $D<1/2$, this is at least $\eta\sqrt n$ for some
$\eta>0$ and all large $n$. Restricting the sum in
Lemma~\ref{lem:field-bound} to these pairs therefore saves
$\eta$ on the right of~\eqref{eq:field-bound}. By the preceding
proof there are at most $\exp((4s-\eta+o(1))\sqrt n)$ such triples.

Discard these exceptions in each of the six tests. The two tests
on the same diagram can no longer hold together, since
$\lambda_1+\lambda'_1\le n+1$. For two different diagrams,
delete the indicated row or column in each. By~\eqref{eq:hr}
there are at most
\[
 n^2p(\lfloor n/2\rfloor)^2p(n)
 =\exp\big((2\beta(1+\sqrt2)+o(1))\sqrt n\big)
\]
possibilities. Since $2\beta(1+\sqrt2)<4s$, all pairwise
overlaps are exponentially smaller than $|\Dcal_n|$. Each test
detects exactly $|\Dcal_n|$ triples by symmetry, proving the claim.
\end{proof}

\section{The semigroup property}\label{sec:semigroup}

\subsection{Removing a positive triple}
A triple of partitions of $m$ has \defn{size} $m$. We call it
\defn{positive} if $g>0$ and \defn{vanishing} if $g=0$.
The \defn{horizontal sum} and \defn{vertical sum} are defined by
\[
 (\lambda+_{\HH}\mu)_r:=\lambda_r+\mu_r,\qquad
 \lambda+_{\VV}\mu:=(\lambda'+_{\HH}\mu')'.
\]
Thus a horizontal sum takes the multiset union of the columns,
and a vertical sum takes the multiset union of the rows.

The \defn{semigroup property} of Christandl, Harrow and
Mitchison~\cite[Thm.~3.1]{CHM07} says that the horizontal sum
of two positive triples is positive. Since
$S^{\lambda'}\cong S^\lambda\otimes\sgn$, conjugating any two
partitions preserves $g$. Thus we can also add vertically in
any two diagrams and horizontally in the third.

A \defn{positive subtraction} removes a positive triple by
selecting columns in all three diagrams, or columns in one and
rows in the other two. If the original triple vanishes, so does
the remainder. Otherwise the semigroup property would give
positivity of the original triple.

\subsection{Two positivity results}
Put $L_\lambda:=\max(\lambda_1,\lambda'_1)$. By
Nwabuisi~\cite[Thm.~1.2]{Nwa26}, there is an absolute constant
$c>0$ such that, for all sufficiently large $m$ and
$\lambda,\mu,\nu\vdash m$,
\begin{equation}\label{eq:geom}
 L_\lambda L_\mu L_\nu\le c m^{5/3}
 \quad\Longrightarrow\quad g(\lambda,\mu,\nu)>0 .
\end{equation}
Indeed, taking both indexing partitions in the matrix of that
theorem to be $(m)$ gives the multiplicity of the trivial
representation in $S^\lambda\otimes S^\mu\otimes S^\nu$.
In particular, \eqref{eq:geom} applies if all three diagrams
have width and height $O(\sqrt m)$.

We will also use the Saxl theorem of OpenAI, as given
in~\cite[Thm.~1.1]{Slo26}. For the \defn{staircase}
$\rho_k:=(k,k-1,\ldots,1)$ we have
\[
             g(\lambda,\rho_k,\rho_k)>0
             \qquad\text{for every }\lambda\vdash k(k+1)/2 .
\]
Here we need no restriction on the sides of $\lambda$.

\section{Counting vanishing triples}\label{sec:families}

\subsection{How many distinct remainders can there be?}
From now on put $R:=\sqrt n$. Recall that $Z(n)$ counts ordered
vanishing triples of size $n$. By Theorem~\ref{thm:rate},
$Z(n)\ge|\Dcal_n|=\exp((4s+o(1))R)$. To prove the matching upper
bound, suppose for a contradiction that
\[
 B:=\limsup_{n\to\infty}\frac{\log Z(n)}R>4s.
\]
Choose a subsequence along which the limit is $B$. Throughout the
proof we may pass to further subsequences and restrict to families
$\mathcal F_n$ of vanishing triples of size $n$ satisfying
$\log|\mathcal F_n|=(B+o(1))R$.

Suppose we can make a positive subtraction of size $(z+o(1))n$
from each triple in $\mathcal F_n$, where $0<z\le1$. All the
remainders are vanishing triples of size $(1-z+o(1))n$.
By the definition of $B$, the number of distinct remainders is
at most
\[
                  \exp\big((B\sqrt{1-z}+o(1))R\big).
\]
Indeed, summing over at most $n+1$ sizes contributes only $o(R)$
to the logarithm. For sizes $o(n)$ we can use~\eqref{eq:hr} directly.
Put $L:=3.25825$. Subtracting the normalized logarithm of this
bound from that of $|\mathcal F_n|$ gives, up to $o(1)$,
\begin{equation}\label{eq:loss}
              B(1-\sqrt{1-z})\ge Bz/2>Lz .
\end{equation}
Here $2L=6.5165<4s$ by Section~\ref{sec:field-constants}.
To reach a contradiction, it suffices to find subtractions for
which the loss is at most $Lz$. We will do this by counting how
many original triples can give the same remainder.

\subsection{Limiting diagrams}
Label the three diagrams $1,2,3$. A diagram gives two lists,
the lengths of its rows and the heights of its columns. For either
list let $Z_j$ be the multiplicity of $j$. Consider the measure
\[
         \sigma_n:=\frac1R\sum_{j\,\ge\,1}Z_j\delta_{j/R}
                   \quad\text{on }(0,\infty).
\]
Thus $\int x\,d\sigma_n=1$. We can assume for each of the six
lists that
\[
          \sigma_n\longrightarrow\sigma=f(x)\,dx+\sigma_{\rm s}
\]
vaguely, i.e., against continuous functions of compact support.
Here $\sigma_{\rm s}$ is singular with respect to Lebesgue measure.
The limit is common to all choices of a triple in $\mathcal F_n$.
We also take limits of $jZ_j/n$ for every fixed $j$.

Indeed, group the triples according to the counts in finitely
many intervals with rational endpoints and at finitely many fixed
lengths. For each fixed number of counts there are polynomially
many groups. Retain a largest group, increasing the number of counts
sufficiently slowly that the logarithm of the number of groups is
$o(R)$. Choose a representative in each retained group. Since
$\sigma_n([\alpha,\infty))\le1/\alpha$, the measures of the
representatives have a vaguely convergent subsequence. The counts
force the same convergence for every choice of representatives,
by approximation of continuous functions by step functions. We
may also take a diagonal subsequence for the fixed lengths.

Divide both coordinates by $R$. For the row list, the height
at $x$ is $\sigma_n((x,\infty))$, using right-continuous steps.
At every continuity point this tends to $\sigma((x,\infty))$,
since the tail beyond $b$ is at most $1/b$. Thus on
compact subsets of the open quadrant the diagrams converge in
area to the region under this graph. The column list gives the
same region with the axes interchanged. Write $A_i$ for the limit
of diagram $i$ and put
\[
                    a_i:=|A_i|=\int_0^\infty x\,d\sigma(x)\le1
\]
using either of its lists. Area can be lost along the axes.
For instance, a first row of length $\lfloor n/2\rfloor$ accounts
for half the area but disappears on every such compact set.

\subsection{Counting diagrams with a given limit}
Let $\pi_i\mathcal F_n$ be the projection to diagram $i$.
Passing to a subsequence, put
\[
     h_i:=\lim_{n\to\infty}\frac{\log|\pi_i\mathcal F_n|}{R},
     \qquad h(b):=(1+b)\log(1+b)-b\log b\quad(b>0),
     \qquad h(0):=0.
\]
We call $h_i$ the \defn{projection entropy}. For either list of
diagram $i$, with density $f$, we have
\begin{equation}\label{eq:entropy}
 B\le\sum_{i\,=\,1}^3 h_i,\qquad
 h_i\le\int_0^\infty h(f(x))\,dx
 \le2\beta\sqrt{\int_0^\infty x f(x)\,dx}\le2\beta\sqrt{a_i}.
\end{equation}

The first inequality follows since $\mathcal F_n$ lies in the
product of its projections. To prove the second, first count the
entries outside $[\alpha R,bR]$, where $0<\alpha<b$. The logarithm
of the number of possibilities, divided by $R$, is at most
\begin{equation}\label{eq:tails}
 v+\int_{(0,\infty)\setminus[\alpha,b]}-\log(1-e^{-vx})\,dx+o(1)
\end{equation}
for any fixed $v>0$. Indeed, in the Euler product with parameter
$e^{-v/R}$ every such list of size at most $n$ has weight at least
$e^{-vR}$. For fixed $v$ the integral tends to zero as $[\alpha,b]$
exhausts the half-line. Then let $v$ tend to zero.

Subdivide $[\alpha,b]$ into intervals $J$ whose endpoints have
zero $\sigma$-measure. In $J$ we distribute $(\sigma(J)+o(1))R$
entries among $R|J|+O(1)$ possible lengths. Counting weak
compositions and using Stirling's formula gives a contribution
of at most
\[
                       |J|h\big(\sigma(J)/|J|\big)+o(1)
\]
to the normalized logarithm. There are only polynomially many
possible totals for a fixed subdivision. As the mesh tends to zero,
the averages $\sigma(J)/|J|$ converge almost everywhere to $f$
by differentiation of measures. Their images under $h$ are
uniformly integrable since $h(b)=o(b)$ at infinity and the total
mass on the compact interval is bounded. This proves the second
inequality in~\eqref{eq:entropy}. Finally, for every $v>0$,
\[
 h(b)\le vxb-\log(1-e^{-vx}),\qquad
 \int_0^\infty-\log(1-e^{-vx})\,dx=\frac{\beta^2}{v}.
\]
Maximizing $h(b)-vxb$ proves the first formula, and expanding the
logarithm proves the second. Integrate with $b=f(x)$ and minimize
over $v$ to obtain~\eqref{eq:entropy}.

\subsection{Corners and short lists}
Each $h_i$ is positive, since the other two sum to at most
$4\beta<B$. We may also assume each diagram has at least $\delta R$
corners for some fixed $\delta>0$. To see this, recall that the
number of corners equals both the number of distinct row lengths
and the number of distinct column heights. On a fixed compact interval as above we may choose at
most $\delta R$ lengths from $O(R)$ possibilities and assign them
positive multiplicities of sum $O(R)$. By the usual binomial bounds
the normalized logarithm of this count tends to zero as $\delta$
tends to zero. Together with~\eqref{eq:tails} and the bound
$p(n)^2$ for the other two diagrams, this gives a family of
exponential rate strictly less than $B$ for small enough $\delta$.
We discard these triples.

We call a length \defn{moderate} if it lies in $[cR,bR]$ for
fixed $0<c<b$. All but at most $2cR+2R/b+O(1)$ corners have both
coordinates in this interval, by distinctness of the coordinates
and the area bound. Thus, choosing $c$ small and $b$ large, we
have $\Omega(R)$ distinct moderate lengths in either list.

Choose an integer $K:=K_n\ge n^{.45}$ with $K/R$ tending to zero
sufficiently slowly. A row or column of length at most $K$ is
\defn{short}. The short rows and short columns are disjoint,
since a diagram with $r$ corners contains $\rho_r$ and hence a
Durfee square of side at least $\lceil r/2\rceil$. We may choose
$K$ so that in each diagram $i$,
\begin{equation}\label{eq:short}
 \frac{\text{number of boxes in short rows and columns}}n
                       =m_i+o(1),\qquad m_i:=1-a_i .
\end{equation}
First take $K:=\lfloor\varepsilon R\rfloor$. Every surviving box
belongs to a row and a column of length greater than $\varepsilon R$.
There are at most $R/\varepsilon$ such rows and at most $R/\varepsilon$ such
columns. Thus the surviving area lies in $[0,1/\varepsilon]^2$
after scaling and has limsup at most $a_i$, by convergence away
from arbitrarily thin strips along the axes. On the other
hand, all boxes in any fixed $[c,b]^2$ survive once $\varepsilon<c$.
Exhausting the quadrant and taking a diagonal sequence proves
\eqref{eq:short}.

We call label $i$ \defn{active} if $m_i>0$. Each short list has
only $\exp(o(R))$ possibilities by~\eqref{eq:tails}. Pass to a
subsequence and refine the family so that the normalized area
of each short list converges. We will sometimes separate the
contributions of the fixed lengths from a list of lengths tending
uniformly to infinity. To do so, choose a cutoff tending to
infinity sufficiently slowly that the normalized area up to this
cutoff tends to the sum of the limits of $jZ_j/n$ over all fixed
$j$. All these choices can be made uniformly over the family.

\section{Positive subtractions}\label{sec:positive}

\subsection{How much of a short column list can be removed?}\label{sec:fixed}
Call the first diagram the \defn{target} and the other two its
\defn{partners}. We want to remove a positive triple by taking columns
of the target and rows of the partners. How many columns of height
one can we use? If the partner pieces coincide, say they have size
$M$, we can use $M$ such columns since $S^{(M)}$ is trivial. In
general Dvir's theorem bounds their number by the area of intersection
of the two pieces. We show that columns of any fixed height can
supply this much area, up to an arbitrarily small error.

Recall that $R=\sqrt n$. A diagram is \defn{balanced} if both sides
are $O(R)$. Sort a list $W$ in decreasing order, append zeros and
write $|W|$ for its sum. Its \defn{profile} is
\[
     W(x):=R^{-1}W_{\lfloor Rx\rfloor+1},\qquad x\ge0.
\]
Thus $\int W=|W|/n$. For moderate rows, taking a fraction $c$ of the
rows in each interval of ranks, up to rounding, changes a limiting
profile $U(x)$ to $U(x/c)$. Indeed, each count of rows above a given
length is multiplied by $c$ up to rounding. Both the area and the
area of intersection of two such lists are multiplied by $c$.

\begin{proposition}[Columns of fixed height]\label{prop:fixed}
Let $U_n,V_n$ be lists of moderate rows in the two partners, with
profiles converging in $L^1$ to $U,V$, respectively. Suppose that
\[
    P:=\int U=\int V>0,\qquad J_*:=\int\min(U,V).
\]
Assume each partner has $\Omega(R)$ distinct moderate row lengths,
which may occur inside or outside the given list. Suppose that
in the target we have columns of a fixed height $t\ge1$ of total
area $(m+o(1))n$ and a list of moderate columns of total area
$(C+o(1))n$ with $\Omega(R)$ distinct heights.

Fix $0<c<1$ and $0<J\le J_*$ such that
\begin{equation}\label{eq:short-budgets}
                   cJ<m,\qquad c(P-J)<C.
\end{equation}
For every $\varepsilon>0$ and all sufficiently large $n$, there
is a positive subtraction in directions $(\HH,\VV,\VV)$ with
the following properties. The target piece consists of the
two types of columns above, with respective areas within
$\varepsilon n$ of $cJn$ and $c(P-J)n$. The partner pieces have
profiles within $\varepsilon$ in $L^1$ of $U(x/c)$ and $V(x/c)$.
In each partner piece at most $\varepsilon n$ boxes come from rows
outside the corresponding list.
\end{proposition}

We will cut the partner pieces into pairs of rectangles of equal
area, preserving their total intersection up to a small error.
For each pair we will construct a positive triple whose first $t$
rows in the target cover at least the area of intersection. We
first explain how to make the areas agree exactly.

\subsection{Choosing rows of a prescribed total size}\label{sec:sum}
Since the row lengths could all be even, for instance, we allow
a fixed divisibility condition on the prescribed sum.

\begin{lemma}\label{lem:select}
Fix $b,\rho>0$ and $0<\alpha<1/2$. There are an integer $D\ge1$
and a constant $\delta>0$ with the following properties for all
sufficiently large $n$. Let $W$ be a list of
positive integers at most $bR$ with at least $\rho R$ distinct
entries.
\begin{itemize}
\item[\textup{(i)}] Every multiple of $D$ in
$[n^{.90},|W|-n^{.90}]$ is the sum of a sublist of $W$.
\item[\textup{(ii)}] Suppose all $M$ entries of $W$ are distinct.
If $D\mid k$ and
$\alpha M\le k\le(1-\alpha)M$, then the sums of $k$ entries include
every multiple of $D$ within $\delta n$ of $k|W|/M$.
\end{itemize}
\end{lemma}

\begin{proof}
We reserve a few pairs of entries to correct rounding errors.
Taking one entry from each pair will give a progression of sums of
bounded step $d$ and span at least $2dbR$. We require its first
term and the number of pairs to be divisible by $d$.

Sort one copy of each distinct entry and pair consecutive entries
disjointly. The gaps sum to at most $bR$, so $\Omega(R)$ pairs have
the same bounded gap $d$, with their smaller entries congruent
modulo $d$. Keep $h:=d\lceil\sqrt R/d\rceil$ of these pairs.
Taking one entry per pair gives a progression of span $dh$.

To extend it, take a residue class modulo $d$ containing $\Omega(R)$
unused distinct entries. Divide $[0,bR]$ into intervals of length $h$.
In each interval pair off entries of this class at distance at least
$\eta h$ until no such pair remains. At most
$(bR/h+1)(\eta h+1)$ entries remain unpaired, so for small fixed
$\eta>0$ we find $\Omega(R)$ pairs. Each gap is a multiple of $d$
at most $h$, so each pair extends the progression by its gap.
Adding $O(R/h)$ pairs, in a number divisible by $d$, gives the
required span and divisibilities.

Take $D$ divisible by every possible $d$. Sort the remaining entries
in each residue class modulo $d$ and group consecutive entries into
sets of $d$, discarding fewer than $d^2$ entries in all. Each set
has sum divisible by $d$ and at most $dbR$. Adding the sets one at
a time translates the progression by steps smaller than its span,
so the translates cover every multiple of $d$ between the extremes.
The reserved and discarded entries have total size $O(R^{3/2})$,
which proves~\textup{(i)}.

For~\textup{(ii)}, use just enough sets to obtain $k$ entries,
counting one per reserved pair. Start with the sets of smallest
sum and exchange them one at a time for those of largest sum.
The translates again overlap. Their extremes differ by $o(n)$
from the sums of the smallest and largest $k$ entries, respectively.
Indeed, at most one set per residue class straddles either cutoff,
so rounding to whole sets and accounting for the pairs changes
only $O(\sqrt R)$ entries.

The mean of the largest $M-k$ entries exceeds that of the smallest
$k$ by at least $M/2$, since subtracting the index from each entry
in increasing order leaves a nondecreasing list. Thus the smallest $k$ sum to at most
$k|W|/M-k(M-k)/2$. The largest $k$ give the symmetric bound, and
$k(M-k)=\Omega(n)$.
\end{proof}

\subsection{Two equal first rows}
Write $(p^a)$ for the rectangle of height $a$ and width $p$.
For two partner rectangles of equal area, we want $t$ equal first
rows in the target. The delicate case is $t=2$ when the ratio of
the heights lies strictly between one and two. We use a pair of
matrices, or \defn{matrix pencil}, to study these two rows together.

\begin{lemma}\label{lem:pencil}
Let $a,b,p,q$ be positive integers with $a<b<2a$ and
$N:=ap=bq$. Set
\[
 c:=p/b=q/a,\quad k:=\lfloor a/(b-a)\rfloor,\quad
 m:=a-k(b-a),\quad \ell:=b-a-m .
\]
Suppose $m>0$. Put $d:=c\ell m$ and $w:=(N-d)/2$.
Then $d,w$ are positive integers and
\begin{equation}\label{eq:pencil}
 g\big((w,w,\theta),(p^a),(q^b)\big)
 \ \ge\ g\big(\theta,((c\ell)^m),((cm)^\ell)\big)
 \qquad(\theta\vdash d,\ \theta_1\le w).
\end{equation}
Every constituent $S^\lambda$ of $S^{(p^a)}\otimes S^{(q^b)}$
satisfies $\lambda_1+\lambda_2\le N-d$.
\end{lemma}

\begin{proof}
Write
\[
 a=k\ell+(k+1)m,\qquad b=(k+1)\ell+(k+2)m.
\]
Then $c\ell=(k+1)p-(k+2)q$ and $cm=(k+1)q-kp$ are integers.
Also $2w=c(ab-\ell m)$ is even, since
\[
 ab-\ell m=k(k+1)\ell^2+2k(k+2)\ell m+(k+1)(k+2)m^2.
\]

Let $A,B,U,W$ be complex vector spaces of dimensions $a,b,2,N$,
respectively. Write a tensor in $A\otimes B\otimes(U\oplus W)$
as $(X,Z)$ according to the last factor. The pencil $X$ will
account for the first two rows and $Z$ for the tail. Put
$G:=\mathrm{GL}(A)\times\mathrm{GL}(B)$ and consider polynomials
satisfying
\[
 F(gX,gZ)=\chi(g)F(X,Z),\qquad
 \chi(g):=(\det g_A)^p(\det g_B)^q\quad(g\in G).
\]
They are homogeneous of degree $N$ by scaling $A$. By Schur--Weyl
duality, $\mathbf S_\lambda(U\oplus W)^*$ occurs in this space with
multiplicity $g(\lambda,(p^a),(q^b))$. Its largest degree in $X$
is $\lambda_1+\lambda_2$, and the subspace of this degree is
\begin{equation}\label{eq:pencil-leading}
 \mathbf S_{(\lambda_1,\lambda_2)}(U)^*
 \otimes\mathbf S_{(\lambda_3,\lambda_4,\ldots)}(W)^* .
\end{equation}
Indeed, order the two letters for $U$ first in a semistandard
tableau. Their number is maximal precisely when they fill the
first two rows. Thus we need a lower bound $d$ on the degree
in $Z$ and $\mathrm{SL}(U)$-invariants at equality, since the
first factor in~\eqref{eq:pencil-leading} has such invariants
exactly when $\lambda_1=\lambda_2$.

\smallskip
\noindent\emph{A dense orbit of pencils.}
Let $P_j$ be the pencil of the two partial derivatives
$\operatorname{Sym}^j U\to\operatorname{Sym}^{j-1}U$ in a basis,
for $j\ge1$. As a tensor it is the polarization map
$\operatorname{Sym}^j U\to\operatorname{Sym}^{j-1}U\otimes U$,
equivariant for $\mathrm{GL}(U)$. For spaces $L,M$ of dimensions
$\ell,m$, identify $B^*$ and $A$ with the source and target of
\[
       T:=(P_k\otimes 1_L)\oplus(P_{k+1}\otimes 1_M).
\]

A morphism $P_j\to P_i$ is a pair of maps of sources and targets
intertwining both derivatives. The space of morphisms has dimension
$\max(0,j-i+1)$. Indeed, dualizing turns the derivatives into
multiplication by $x,y$ on binary forms. The map $E$ from degree
$i-1$ to degree $j-1$ must satisfy $yE(xh)=xE(yh)$ for each
monomial $h$ of degree $i-2$. Thus consecutive monomials have the
same ratio of image to input. The common multiplier is a polynomial
since the monomials have no common factor. For $i=1$ it is $E(1)$.
Every multiplier of degree $j-i$ works and determines both maps.

Consequently the stabilizer $H$ of $T$ acts by block upper triangular
matrices on $A,B^*$ with diagonal group
$\mathrm{GL}(L)\times\mathrm{GL}(M)$ and off-diagonal space of
dimension $2\ell m$. Since
\[
             \dim G-\dim H=a^2+b^2-(\ell+m)^2=2ab,
\]
the orbit $GT$ is open and dense in $A\otimes B\otimes U$.

Its complement has codimension at least two. Otherwise, since $G$
is connected, an irreducible equation for a divisorial component
would transform by a character of $G$. The character is trivial on
$H$ since the equation does not vanish at $T$. The two determinant
characters restrict to $\mathrm{GL}(L)\times\mathrm{GL}(M)$ with
exponent vectors $(k,k+1)$ and $(-(k+1),-(k+2))$. These vectors are
linearly independent. The character is therefore trivial on $G$,
making the equation constant on the dense orbit, a contradiction.

\smallskip
\noindent\emph{Evaluation at the pencil.}
Evaluation at $X=T$ identifies our polynomials with polynomials
$f$ in $Z$ satisfying $f(hZ)=\chi(h)f(Z)$ for $h\in H$. Indeed,
this condition makes the following inverse well defined on the orbit,
\[
                       F(gT,Z):=\chi(g)f(g^{-1}Z).
\]
It is regular there. To find $g$ locally, solve the linear equations
for a morphism $T\to X$ on $A,B^*$. Their rank is constant on the
orbit. Near $X_0$ fix the free coordinates at the values for an
isomorphism $T\to X_0$ and solve using a nonvanishing minor. The
solution remains invertible on a Zariski neighborhood.
Since a nonconstant reduced denominator would give a pole in
codimension one, $F$ extends to a polynomial with the same
transformation law and degree in $Z$.

On the diagonal group the character $\chi$ restricts to
$(\det g_L)^{-cm}(\det g_M)^{c\ell}$. Scaling $L$ by $z$ therefore
multiplies $f(Z)$ by $z^{-d}$. The weights on $A\otimes B$ are
$-1,0,1$, so every monomial of $f$ has degree at least $d$.
At equality only the block of $Z$ from the first source summand to
the second target summand can occur. The projection onto this
block is equivariant for $H$, with the unipotent part acting
trivially, by upper triangularity.

The block belongs to
\[
 M\otimes L^*\otimes
 \operatorname{Sym}^k U\otimes(\operatorname{Sym}^k U)^*\otimes W .
\]
Contracting the two symmetric powers by the trace gives a
surjection onto $M\otimes L^*\otimes W$. Every polynomial there
of character $(\det g_L)^{-cm}(\det g_M)^{c\ell}$ pulls back to
a polynomial $f$ of the required type. By Schur--Weyl duality the
space of these polynomials contains $\mathbf S_\theta(W)^*$ with
multiplicity $g(\theta,((c\ell)^m),((cm)^\ell))$.

The extensions $F$ are $\mathrm{SL}(U)$-invariant. Indeed, the action
on the last factor of $T$ is undone by the simultaneous actions on
$A,B^*$, both of determinant one. On the projected block these
actions preserve the trace. The assertion follows by evaluation at
$T$. Since the first factor in~\eqref{eq:pencil-leading} is
one-dimensional for equal rows, this proves~\eqref{eq:pencil}
and the bound on $\lambda_1+\lambda_2$.
\end{proof}

When $m=0$, we have $a=k\ell$, $b=(k+1)\ell$. In this case
\begin{equation}\label{eq:pencil-det}
          g\big(((N/2)^2),(p^a),(q^b)\big)>0 .
\end{equation}
Indeed, a pencil $X\in A\otimes B\otimes U$ induces by multiplication
a square map
\[
 \operatorname{Sym}^{k-1}U\otimes B^*
      \longrightarrow\operatorname{Sym}^kU\otimes A .
\]
Its determinant is nonzero at $P_k\otimes1_L$. To see this it
suffices to check one block. Over $\mathbb C(x,y)$ the kernel of
$x\partial_{z_1}+y\partial_{z_2}$ on binary forms of degree $k$ in
$z_1,z_2$ is spanned by $(yz_1-xz_2)^k$. Its coefficients in
$\mathbb C[x,y]$ are relatively prime, so there is no nonzero
element of the kernel with coefficients homogeneous of degree $k-1$
in $x,y$. The determinant transforms with exponents $(k+1,k)$ on
$A,B$ and is invariant under $\mathrm{SL}(U)$. Since $(p,q)$ is an
integral multiple of $(k+1,k)$, the corresponding power of the
determinant gives~\eqref{eq:pencil-det} by Schur--Weyl duality.

\subsection{Three rectangles}
When the height ratio is at most $t-1$, we can arrange that
the first $t$ rows occupy the entire target.

\begin{lemma}\label{lem:manyrows}
Fix an integer $t\ge2$ and a rational number $r\in[1,t-1]$.
There exist positive integers $a_0,b_0,p_0,q_0,w_0$ such that
$b_0/a_0=p_0/q_0=r$, $tw_0=a_0p_0=b_0q_0$, and
\[
 g\big(((hjw_0)^t),((jp_0)^{ha_0}),((jq_0)^{hb_0})\big)>0
       \qquad\text{for all integers }h,j\ge1.
\]
\end{lemma}

\begin{proof}
Write $r=b_*/a_*$ for positive integers $a_*,b_*$. Subdivide
$[0,1]$ into $a_*$ equal intervals and independently into $b_*$
equal intervals. Form a bipartite graph on these two collections
by joining two intervals when their intersection has positive
length. Give the edge this length as weight. The maximum degree
is at most $\lceil r\rceil+1\le t$, so K\H{o}nig's theorem gives
a proper edge coloring with $t$ colors. Take $t$ disjoint copies
of the graph, one for each cyclic shift of the colors, and divide
all weights by $t$. Put $a_0:=ta_*$ and $b_0:=tb_*$.

For each edge put the square root of its weight in the entry
indexed by its color and its two endpoints in a tensor
\[
             v\in\mathbb C^t\otimes\mathbb C^{a_0}
                            \otimes\mathbb C^{b_0}.
\]
Set all other entries to zero. For each factor, take the Gram
matrix of the slices of $v$ obtained by fixing the corresponding
index. Each of these three matrices is scalar. Indeed, any two
indices of a nonzero entry determine the third, so the slices are
orthogonal. Each color has total weight $1/t$ and each vertex has
total weight $1/a_0$ or $1/b_0$ according to its side.

View $v$ as a matrix $X$ with the last index labeling its columns.
Then $XX^*$ is a density matrix with the first two Gram matrices as
marginals. Its nonzero eigenvalues are those of $X^*X$, the third
Gram matrix. By Klyachko's theorem on rational spectra~\cite[Thm.~2.3]{CHM07},
some common multiple of these three spectra gives a positive triple
of partitions. The spectra are uniform on $t,a_0,b_0$ entries, so
we obtain the required rectangles for $h=j=1$.

Finally, add $h$ copies in directions $(\HH,\VV,\VV)$ and then
$j$ copies in directions $(\HH,\HH,\HH)$.
\end{proof}

\subsection{How much area can the first rows occupy?}
For two rectangles $A:=(p^a)$ and $B:=(q^b)$ of area $N$ with
$r:=b/a=p/q\ge1$, the fraction of their area in the intersection
is $1/r$. The next result explains the role of this fraction in
Proposition~\ref{prop:fixed}.

\begin{corollary}\label{cor:rectangles}
Fix $t\ge1$ and a rational ratio $r\ge1$. There is a rational
number $\gamma\in[1/r,1]$ with the following property. Suppose
that $a,b,p,q$ are as above, all of order $R$ and divisible by
a suitable fixed integer depending on $t,r$.
Put $w:=\gamma N/t$. Then for all sufficiently large $n$ we have
\[
                    g((w^t,\theta),A,B)>0
\]
for every balanced $\theta$ of size $(1-\gamma)N$ which can be
written as a vertical sum of $t$ diagrams of equal size.
\end{corollary}

\begin{proof}
First let $t=1$. Take $\gamma:=1/r$ and put $I:=|A\cap B|=\gamma N$.
When $r=1$ we use the trivial representation. Otherwise Dvir's
formula~\cite[2.4]{Dvi93} gives
\begin{equation}\label{eq:rectangle-dvir}
 g((I,\theta),A,B)
 =\left\langle [A/(A\cap B)]\otimes[B/(A\cap B)],[\theta]\right\rangle ,
\end{equation}
where brackets denote ordinary or skew characters. Both skew
diagrams are translates of balanced rectangles of the same area
$\Theta(n)$. Thus~\eqref{eq:geom} gives positivity.

For $t\ge2$ and $1\le r\le t-1$ we may take $\gamma:=1$ by
Lemma~\ref{lem:manyrows}. Indeed, once $a_0\mid a$ and $p_0\mid p$,
the prescribed ratio gives $a/a_0=b/b_0$ and $p/p_0=q/q_0$.

For $t=2$ and $1<r<2$, use the notation of
Lemma~\ref{lem:pencil} and take
\[
                 \gamma:=1-\frac{\ell m}{ab}\ge\frac1r,
\]
since $\ell+m=b-a$ and $m\le a$. This depends only on $r$.
When $m=0$ apply~\eqref{eq:pencil-det}. Otherwise $\ell,m$ are
of order $R$, and the two smaller rectangles on the right
of~\eqref{eq:pencil} are balanced of area $d=\Theta(n)$.
Apply~\eqref{eq:geom} to that coefficient.

It remains to treat $t\ge3$ and $r>t-1$, or $t=2$ and $r\ge2$.
Split $A$ horizontally and $B$ vertically into $t$ identical
rectangles each, taking $t\mid p,b$. Each resulting pair consists
of $((p/t)^a)$ and $(q^{b/t})$. Its intersection occupies the
fraction
\[
                    \gamma:=\min\{r/t,t/r\}\ge1/r
\]
of its area, since $r^2\ge t$. If $r<t$, interchange the two rectangles
in each pair so that the ratio is at least one. Apply the case
$t=1$ to each pair using one of the $t$ summands of $\theta$
as the tail.
Adding vertically in the target, horizontally in $A$ and
vertically in $B$ gives the result.
\end{proof}

\subsection{Choosing the remaining columns}
Suppose we want a target piece of the form $(w^t,\theta)$.
Each column of height $j>t$ contributes $j-t$ boxes to $\theta$.
After choosing these columns we complete the first $t$ rows
with columns of height $t$. We will also need pieces formed
entirely of moderate columns, for which the shift is zero.

\begin{lemma}\label{lem:padding}
Let the available list of moderate columns have total area
$(C+o(1))n$ and $\Omega(R)$ distinct heights. Fix a finite
collection of nonnegative integer shifts $\tau_i$ and positive
real numbers $x_i$ with $\sum_i x_i<C$. There is a fixed integer
$D$ such that for any multiples $X_i$ of $D$ with $X_i/n\to x_i$,
we can choose disjoint sublists $W^{(i)}$ satisfying
\[
                  \sum_{j\,\in\,W^{(i)}}(j-\tau_i)=X_i
\]
for all sufficiently large $n$. For each $\tau_i>0$, the diagram
formed by the shifted columns can be written as a vertical sum
of $\tau_i$ diagrams of equal size.
\end{lemma}

\begin{proof}
Reserve two sets of $\Omega(R)$ distinct heights for each request.
Take all these sets disjoint and their total area less than
\[
           \tfrac n2\min\{\min_i x_i,C-\textstyle\sum_i x_i\}.
\]
Include all but fewer than $D$ entries of the first set so that
their shifted sum is divisible by $D$. Indeed, by comparing partial
sums we can remove a nonempty sublist of sum divisible by $D$
whenever at least $D$ entries remain.

Use the second set and the unused common supply to make up the
difference by Lemma~\ref{lem:select}\textup{(i)} on shifted lengths.
The bound on the reserves leaves a margin of order $n$ at both
ends of the allowed interval, since shifting costs only $O(R)$
boxes. Each shifted diagram now has $\Omega(R)$ distinct column
heights, hence as many distinct row lengths by counting corners.

For $t:=\tau_i>1$, repeat the construction on its rows with zero
shift and $t-1$ requests of size $X_i/t$. The remaining rows give the
last piece. This uses only the bound $O(R)$ on lengths and the lower
bound on the number of distinct lengths, both fixed in advance.
Thus we can take $D$ divisible by the divisors in the first step
and by $t$ times each divisor in the second.
\end{proof}

\subsection{From rectangles to arbitrary row lists}
\begin{proof}[Proof of Proposition~\ref{prop:fixed}]
We first cut the limiting diagrams into rectangles, then realize
the cuts with actual rows and columns. Lengths are in units of
$R$ and areas in units of $n$ unless stated otherwise. We may
pass to subsequences when taking limits, since we could start
with any sequence of failures for a fixed $\varepsilon>0$.

\smallskip
\noindent\emph{Matching the rows.}
Pair the rows of $U,V$ by rank, appending zeros as needed.
Fix a small $\eta>0$. By monotonicity we can divide the rank
interval into finitely many intervals on which each length varies
by at most $\eta$, separating the padded zeros and ignoring
endpoints. Replace lengths on each interval by their means and
take a fraction $c$ of its rows. The two diagrams have area $cP$
and intersection $cJ_*+O(\eta)$.

On each interval compare the areas on the two sides. Equal areas
give identical rectangles. The remaining differences sum to zero,
so pair intervals of opposite signs, splitting them proportionally
until the differences cancel in each pair. This preserves both
means. We obtain pairs of strips of equal area, each using one
or two intervals. In the latter case, interchanging the partners
if necessary, the strips have the form
\[
       (x^a,z^b),\qquad(y^a,w^b),\qquad
       x>y\ge w>z\ge0,\qquad a(x-y)=b(w-z).
\]
As in Figure~\ref{fig:rectangles}, split both strips horizontally,
taking out the two common rectangles $(z^{a+b})$ and $((y-w)^a)$.
The remaining rectangles are
\[
                  ((x-y+w-z)^a),\qquad ((w-z)^{a+b}).
\]
We omit rectangles of zero width. Each pair has equal areas, and
the three areas of intersection sum to
\[
            z(a+b)+(y-w)a+(w-z)a=ay+bz,
\]
the original area of intersection. This equality is the reason
for pairing the rows by rank.
\begin{figure}[ht]
\centering
\begingroup
\setlength{\unitlength}{1pt}
\setlength{\fboxsep}{0pt}
\newcommand{\blockpair}[4]{%
  \put(#1){\makebox(0,0)[bl]{\colorbox{#2}{\rule{0pt}{#4pt}\hspace{#3pt}}}}%
  \put(#1){\framebox(#3,#4){}}}
\begin{picture}(388,91)
\blockpair{17,9}{darkblue!8}{40}{58}
\blockpair{57,38}{darkblue!8}{40}{29}
\blockpair{97,38}{darkblue!30}{80}{29}
\put(17,70){\makebox(40,14){$z$}}
\put(57,70){\makebox(40,14){$y-w$}}
\put(97,70){\makebox(80,14){$x-y+w-z$}}
\put(0,38){\makebox(17,29){$a$}}
\put(0,9){\makebox(17,29){$b$}}
\put(184,32){\makebox(38,16){$\longleftrightarrow$}}
\blockpair{238,9}{darkblue!8}{40}{58}
\blockpair{278,9}{darkblue!30}{40}{58}
\blockpair{318,38}{darkblue!8}{40}{29}
\put(238,70){\makebox(40,14){$z$}}
\put(278,70){\makebox(40,14){$w-z$}}
\put(318,70){\makebox(40,14){$y-w$}}
\put(221,38){\makebox(17,29){$a$}}
\put(221,9){\makebox(17,29){$b$}}
\end{picture}
\endgroup
\caption{Splitting a pair of equal-area strips into rectangles.
The light rectangles match exactly. The dark rectangles have
the same area and may have different heights.}
\label{fig:rectangles}
\end{figure}

\smallskip
\noindent\emph{Choosing rows of exactly equal total size.}
We will round each row count to a multiple of $H\sim\delta R$
for small fixed $\delta>0$. Thus the heights of the rectangles
will have fixed rational ratios. To make up for rounding errors
in area we allow each strip a few additional rows.

Keep a fraction slightly larger than $c$ of each rank interval
for the \defn{main rows} of the strips using that interval. We can still reserve $\Omega(R)$ distinct
moderate row lengths in each partner. Indeed, mark one occurrence
of each such length and sample marked and unmarked rows separately.
For a fraction $f$, take row $j$ in a list when
$\lfloor fj\rfloor>\lfloor f(j-1)\rfloor$. The discrepancy in
any interval is at most one. Round the rank endpoints to integers
and omit padded zeros. By $L^1$ convergence, only $o(R)$ rows
fall outside the prescribed length intervals enlarged by $\eta$
at each end. Discard these rows.

For each strip in each partner reserve a separate set of $\Omega(R)$
additional rows of distinct moderate lengths in an interval of width
at most $\eta R$. A finite subdivision gives such sets. Pass to a
subsequence on which their normalized counts and areas converge.
Choose $\sigma>0$ smaller than every limiting area. From a set of
limiting area $S$ we plan to take a fraction $\sigma/S$ of the
rows, adding area $\sigma$ to each strip.

Fix $\delta$ sufficiently small. For each group of main or additional
rows with intended count $v$ in scaled units, take
$H\lfloor v/\delta+1/2\rfloor$ rows. The error in the scaled count
is at most $\delta+o(1)$, so the supplies suffice.

Let $D$ be a sufficiently divisible fixed integer and take $D\mid H$.
We can select the main rows in each interval in these exact counts,
preserving their limiting mean lengths and making each sum divisible
by $D$. Sort within each residue class modulo $D$ and form packets
of $D$ consecutive rows, losing fewer than $D^2$ rows. Each packet
has sum divisible by $D$. Allocate packets to the strips in turn,
sampling the required fraction of the remaining packets in each
class as above. Adjust $O(1)$ packets to obtain the exact counts. At any length at most one packet per class
straddles the cutoff. Thus each selection is proportional up to
$O(1)$ rows at every cutoff, which preserves the limiting means.

For two strips of original area $A$, prescribe the same multiple
of $D$ within $D$ of $(A+\sigma)n$ on both sides. The sum still
needed after taking the main rows, divided by $n$, is
$\sigma+O(\delta)+o(1)$. The prescribed number of additional rows
times their available mean length, divided by $n$, is also
$\sigma+O(\delta)+o(1)$. Since each fraction $\sigma/S$ is strictly
between zero and one, Lemma~\ref{lem:select}\textup{(ii)} gives
the exact sum with the prescribed count for small enough $\delta$.
The divisor required here depends only on the bounds for the
additional sets and the chosen fractions.

\smallskip
\noindent\emph{Cutting rectangles out of the strips.}
Keep the column intervals of the real rectangles. In each strip
exclude the possible endpoints of its rows. These lie in at most
three intervals of total width $O(\eta)$, two for main rows and
one for additional rows. On each surviving interval every group
of rows either reaches all its columns or none. Thus the height
is a fixed integer multiple of $H$. In scaled units it differs
from the original height by $O(\sigma+\delta)+o(1)$, arbitrarily
little relative to any positive original height once $\eta$ is fixed.

Within each pair of real rectangles, match the surviving intervals
in order by area, using the new limiting heights. Split intervals
as needed until one side is exhausted. Excluding row endpoints
costs $O(\eta)$ in area, since the sum of the strip heights is
bounded independently of $\eta$. Indeed the main rows are moderate
and we may take the additional rows arbitrarily few in scaled units.
The changes in height cost arbitrarily little area for fixed $\eta$.
As each original pair had equal areas, the unmatched area is at
most the sum of these losses.

For equal-area rectangles, the fraction of area in the intersection
is the smaller height divided by the larger. This fraction changes
arbitrarily little under the perturbation above. Let $A_i$ be the
limiting areas of the matched pairs and $\gamma_i$ the fractions
from Corollary~\ref{cor:rectangles}. As $\eta$ tends to zero with
$\sigma,\delta$ sufficiently small in that order, we have
\[
        \sum_i A_i=cP+o(1),\qquad
        G:=\sum_i\gamma_i A_i\ge cJ_*-o(1).
\]
Since $0<J\le J_*$, choose $0<q<1$ with $qG$ just below $cJ$.

Use a fraction $q$ of each matched width. For heights $iH,jH$
take widths $jM,iM$, respectively, to make the areas agree exactly.
Rounding $M$ down to a multiple of any fixed integer changes the
widths by $o(R)$. Since $q<1$, the rectangles fit and the unused
columns in each pair of strips have equal areas of order $n$.

\smallskip
\noindent\emph{Completing the target.}
For a matched pair of actual area $N$ and fraction $\gamma$ in
Corollary~\ref{cor:rectangles}, put $w:=\gamma N/t$. Choose moderate
columns with list of heights $W$ satisfying
\[
                        \sum_{j\,\in\,W}(j-t)=(1-\gamma)N.
\]
Take none if $\gamma=1$. If we chose $k$ columns, add $w-k$ columns
of height $t$, possible since $w=\Theta(n)$ and $k=O(R)$.
The first $t$ rows now have length $w$, and the shifted columns
form the balanced tail. For the unused columns in each pair of
strips request moderate columns of the common area with zero shift.

All nonzero requests have order $n$. The columns of height $t$
have total normalized area tending to $qG$, arbitrarily close to
$cJ$. The moderate columns therefore have total normalized area
arbitrarily close to $c(P-J)$. By~\eqref{eq:short-budgets} both
supplies suffice. The limiting requests are determined by the real
widths, the rounded heights and $q$. Thus we can choose the
divisors in Lemma~\ref{lem:padding} first, then take $D,H,M$
sufficiently divisible for that lemma, Lemma~\ref{lem:select} and
Corollary~\ref{cor:rectangles}, clearing the denominators of the
$\gamma_i$ as well. The strip sums are multiples of $D$, so this
also gives the divisibility for the unshifted requests.

Lemma~\ref{lem:padding} supplies the columns and the vertical
splitting of each tail required by Corollary~\ref{cor:rectangles}.
For the unused parts of the strips all three diagrams are balanced
of common size $\Theta(n)$, so~\eqref{eq:geom} applies. Add
horizontally throughout each pair of strips, then combine the
strips in directions $(\HH,\VV,\VV)$.

Finally, replacing the main rows by their interval means costs
$O(\eta)$ in $L^1$. Indeed, pair the rows in their original
intervals before sorting, which can only decrease the sum of
absolute differences. For fixed $\eta$, the errors in counts and
the total area of additional rows can be made arbitrarily small
by the choices of $\sigma,\delta$. Only these additional rows
can come from outside the prescribed lists.
\end{proof}

\subsection{Short heights tending to infinity}\label{sec:div}
When the short heights tend to infinity, \eqref{eq:geom} applies
even to small groups of columns. We can then use nearly the
entire area of the partners, whatever their intersection.

\begin{lemma}\label{lem:packing}
Consider a fixed finite number of pairs of rectangles of equal
area within each pair, with all sides of order $R$. In each pair
write the heights as $ah,bh$ and widths as $bw,aw$, respectively,
where $a,b$ are fixed positive integers that may depend on the pair.
Let $C$ be the limit of the sum of the areas of one rectangle
from each pair divided by $n$. Suppose that the target has
$\Omega(R)$ distinct moderate column heights.

Take $q\asymp n^{.41}$ divisible by a suitable fixed integer and
require $q\mid w$ in every pair. For any sufficiently
small fixed $\xi>0$, suppose we are given columns of total area
$(C-\xi+o(1))n$ with heights tending uniformly to infinity and at
most $K=o(R)$. We can choose a target piece for each pair of
rectangles so that the resulting triples are positive. Their
horizontal sum in the target uses all but $o(n)$ boxes of the
given columns and $(\xi+o(1))n$ boxes of moderate columns.
\end{lemma}

\begin{proof}
Distribute the columns among the pairs in proportion to their
areas, up to $O(K)$ boxes per pair. In each partner cut the
width into $w/q$ strips, of widths $bq,aq$, respectively.
We will fill these strips from the top down. For this we group
the target columns into sets of area $abqj$, with $j=o(R)$,
each giving a positive triple with the rectangles
\begin{equation}\label{eq:small-rectangles}
                  ((bq)^{aj}),\qquad ((aq)^{bj}).
\end{equation}

\smallskip
\noindent\emph{Heights $i\le n^{.28}$.}
Take groups of $abq$ columns of each height $i$, so $j=i$.
The incomplete groups have total area $O(qn^{.56})=o(n)$.
Write $q$ as a sum of integers between $i$ and $2i$ and split
all three rectangles horizontally according to this sum.
Each triple has size of order $i^2$ and sides $O(i)$, so
\eqref{eq:geom} applies since $i$ tends to infinity.

\smallskip
\noindent\emph{Larger heights.}
Divide these into intervals $(J,2J]$, starting with $J=n^{.28}$
and doubling $J$ at each step. Put $T:=\max(q,J)$.
In each interval repeatedly take a nonempty group of at most
$abq$ columns with sum divisible by $abq$, by comparing partial
sums, until fewer than $abq$ columns remain. Each group has
area at most $2abqJ$. Combine successive groups until their
area reaches $qT$, then start again. The loss is $O(qT)$ per
interval and $O(q^2\log n+qK)=o(n)$ in all.

Each combined group has area $\Theta(qT)$ and hence $j=\Theta(T)$.
The partner sides are $O(T)$, and the target has height at most
$2J$ and width $O(qT/J)$. Thus the product of the three largest
sides is
\[
 \begin{cases}
 O(q^4/J)=o(q^{10/3}) & \text{if }J\le q,\\
 O(J^3)=o((qJ)^{5/3}) & \text{if }J>q .
 \end{cases}
\]
Indeed $q^{2/3}=o(n^{.28})$ and $R^{4/5}=o(q)$.
This gives positivity by~\eqref{eq:geom}.

\smallskip
\noindent\emph{Filling the strips.}
Stack the rectangles in~\eqref{eq:small-rectangles} by addition
in directions $(\HH,\VV,\VV)$. Start a new pair of strips whenever
the next group would bring the sum of the parameters $j$ above
$(1-\xi/(2C))h$. Since the largest $j$ is $o(R)$, each strip
closed in this way falls short of this bound by $o(R)$. All groups
fit since the fraction of area they require tends to $1-\xi/C$.

In each pair of strips the remaining height parameter $r$ is of
order $R$. Choose moderate columns of total area $abqr\asymp n^{.91}$
by Lemma~\ref{lem:select}\textup{(i)}, imposing the required
divisibility on $q$. These requests together use $(\xi+o(1))n$
boxes. Since each moderate column contains $\Omega(R)$ boxes, for
small enough $\xi$ at least half the distinct moderate heights
remain available throughout. Each triple has
sides $O(R)$, so \eqref{eq:geom} applies since $.91\cdot5/3>3/2$.
Adding the strips horizontally finishes the proof.
\end{proof}

\begin{corollary}\label{cor:div}
Proposition~\ref{prop:fixed} holds with $0<J\le P$ if the columns
of height $t$ are replaced by a list of short columns with heights
tending uniformly to infinity.
\end{corollary}

\begin{proof}
Reserve a small set of $\Omega(R)$ distinct moderate target
columns, leaving $\Omega(R)$ distinct heights and limiting area
greater than $c(P-J)$ in the remaining list. Construct the strips
and matched rectangles as before. Their total normalized area is
arbitrarily close to $cP$. Take a common fraction strictly less
than one of each matched width to obtain a total normalized area
arbitrarily close to $cJ$. We may round the widths as required
by Lemma~\ref{lem:packing}, since $q=o(R)$.

Choose slightly less than this area in short columns, stopping
within $K$ boxes of the prescribed amount. Apply
Lemma~\ref{lem:packing} with the reserved set, taking the difference
in areas sufficiently small. As before the strip remainders have
equal areas of order $n$ in each pair. Fill these with moderate
columns from the remaining list by Lemma~\ref{lem:padding} with
zero shift, and apply~\eqref{eq:geom}. The same profile estimates
hold.
\end{proof}

\section{At most one active label}\label{sec:one}

\subsection{Removing the last short rows and columns}

A list of short columns may contain only $o(n)$ boxes and still
make the diagram too wide for~\eqref{eq:geom}. We first show how
to remove all but a bounded number of such columns.

\begin{lemma}\label{lem:last-short}
Let $N\le n$ with $N=\Theta(n)$. Suppose each of three partitions
of $N$ has $\Omega(R)$ corners and its short rows and columns
together contain $o(n)$ boxes. Then the triple is positive for
all sufficiently large $n$.
\end{lemma}

\begin{proof}
We treat the short columns of one target diagram. Choose a set
of moderate rows of distinct lengths in each partner and two
disjoint sets of moderate columns of distinct heights in the
target. All four sets can have $\Omega(R)$ entries, hence
$\Omega(n)$ boxes. Let $D$ be a common multiple of the four
divisors in Lemma~\ref{lem:select}.

For sufficiently small fixed $\varepsilon>0$, choose a multiple
$P\sim\varepsilon n$ of $D$. By Lemma~\ref{lem:select}\textup{(i)}
take rows of total size $P$ from each partner set. Each resulting
strip has $\Omega_\varepsilon(R)$ rows of distinct lengths. Thus
it has a column of every height from one to its number of rows.
In particular we can remove the same staircase $\rho_k$ horizontally
from both strips. Take $k\sim cR$ divisible by $2D$, with $c>0$
small enough that both staircases fit and
\[
              A:=|\rho_k|=k(k+1)/2<P/2 .
\]

In the target take all but fewer than $D$ short columns so that
their total size $E$ is divisible by $D$. Indeed, among any $D$
integers a nonempty group sums to zero modulo $D$, by comparing
partial sums. Keep taking such groups until fewer than $D$
columns remain. Since $E=o(n)$ and $D\mid A$, we may use
Lemma~\ref{lem:select}\textup{(i)} to take columns of total size
$A-E$ from the first target set and $P-A$ from the second.
Together with the chosen short columns, the first selection gives
a partition of $A$. It forms a positive triple with the two
staircases by the Saxl theorem in Section~\ref{sec:semigroup}.
The second selection and the two strip remainders are balanced
of size $P-A=\Theta(n)$, so~\eqref{eq:geom} applies. Adding
horizontally in all three diagrams recovers the two strips and
the chosen target columns. We can therefore subtract these
pieces in directions $(\HH,\VV,\VV)$.

The target now has width at most $n/K+D$, since all but fewer
than $D$ columns have height greater than $K$. Further deletions
can only decrease the width. Let $\varepsilon$ tend to zero
sufficiently slowly. Only $o(R)$ moderate entries and at most
$K$ distinct short heights were removed, so each diagram still
has $\Omega(R)$ corners. The short entries still contain $o(n)$
boxes. Indeed, removing columns of height at most $bR$ changes
only the first $bR$ rows, which can contain at most $bRK=o(n)$
boxes in short rows. The same holds with rows and columns
interchanged.

Repeat for all six lists, conjugating the target and one partner
to treat short rows and undoing the conjugations afterwards.
The common size remains $\Theta(n)$. Since $K\ge n^{.45}$, the
product of the three largest sides is $O(n^{1.65})$. Apply
\eqref{eq:geom} once more and use the semigroup property.
\end{proof}

\subsection{The two intersections}

\begin{proposition}\label{prop:two-active}
The family $\mathcal F_n$ in Section~\ref{sec:families} has at
least two active labels.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:last-short} rules out the case of no active labels.
Suppose there is just one and call its diagram the target. Let
$m_{\HH},m_{\VV}$ be the limiting areas of its short columns
and short rows in units of $n$, and put $m:=m_{\HH}+m_{\VV}$.
The limiting partner diagrams $U,V$ have area one. Thus convergence
in area on compact subsets of the open quadrant implies convergence
in $L^1$ by exhaustion. Put
\[
                   J_0:=|U\cap V|,\qquad J_1:=|U\cap V'|,
\]
where $V'$ is the transpose of $V$. We claim that
\begin{equation}\label{eq:one-intersection}
                     m<\min(J_0,J_1).
\end{equation}

Suppose $m\ge J_\ell$. Transpose the second partner if $\ell=1$.
In this orientation the partner partitions $\mu,\nu$ satisfy
$I:=I(\mu,\nu)=(J_\ell+o(1))n$ uniformly over the family.
Record the target by its two short lists and the diagram left
after deleting them. These data determine the target since the
two lists lie beyond the Durfee square in disjoint directions.
There are $\exp(o(R))$ choices for the lists and the remaining
diagram has size $(1-m+o(1))n\le n-I+o(n)$. Thus the number of
targets for this pair is at most $p(n-I)\exp(o(R))$, even after
summing over sizes. This follows from~\eqref{eq:hr} and
$\sqrt{x+y}\le\sqrt x+\sqrt y$ for $x,y\ge0$, including when
$n-I=o(n)$. Summing over the partners contradicts
Theorem~\ref{thm:rate}, since $B>4s$. This proves
\eqref{eq:one-intersection}.

\smallskip
\noindent\emph{The order of the subtractions.}
Choose $m<\theta<\min(J_0,J_1)$. In each subtraction the short
entries will account for a fraction $\theta$ of the target piece.
Thus the normalized areas to remove in the two directions are
\[
           P_{\HH}:=m_{\HH}/\theta,\qquad
           P_{\VV}:=m_{\VV}/\theta.
\]
Their sum is $m/\theta<1$. We first describe the removals for
the limiting diagrams.

Taking a fraction $q$ of the rows proportionally throughout the
row list scales the vertical coordinate of the remainder by
$1-q$, since the height at any horizontal coordinate counts the
rows reaching it. Taking columns similarly scales the horizontal
coordinate. In both cases the selected diagrams have the same
ratio of intersection area to common area as the original pair.

For the short columns of the target, take the fraction
\[
                      q:=1-\sqrt{1-P_{\HH}}
\]
first of the rows in both partners and then of the remaining
columns in both. For the second subtraction conjugate the two
selected partner pieces to apply Proposition~\ref{prop:fixed}
or Corollary~\ref{cor:div}. The directions are $(\HH,\VV,\VV)$
and $(\HH,\HH,\HH)$, respectively. Both intersection ratios
are $J_0$ and the total area taken is $q+(1-q)q=P_{\HH}$.

The remaining partners have now been scaled by $1-q$ in
\emph{both} coordinates. Hence the intersection ratio after
transposing one of them is still $J_1$. Conjugate that partner
and the target, and take the fraction $P_{\VV}/(1-P_{\HH})$
of both remaining row lists. This treats the short rows of the
original target. Omit any step of area zero.

\smallskip
\noindent\emph{Passing to finitely many subtractions.}
Fix an arbitrarily small tolerance. In each short list retain
finitely many fixed lengths and the list tending to infinity,
omitting less than the tolerance in limiting area. Decrease each
positive amount slightly to leave a strict surplus. Use these
reduced amounts to compute the fractions above. Within each of
the three steps split the area among the retained types in
proportion to their contributions to the short area. This gives
a finite sequence of subtractions. We may perform them successively,
since repeated proportional selections in the same direction
multiply the scale factors of the remainders.

Suppose the next subtraction has prescribed area $Q$ and the
partners have area $A$ in the limiting construction. The desired
fraction is $Q/A$. Take proportional
sublists in the two partners of common limiting area $P$ slightly
larger than $Q$. Their intersection area exceeds $\theta P$.
Use Proposition~\ref{prop:fixed} or Corollary~\ref{cor:div} with
$c:=Q/P$ and $J:=\theta P$. The required short and moderate
areas in the target are then
\[
                   cJ=\theta Q,\qquad c(P-J)=(1-\theta)Q .
\]

To justify these choices, first restrict the partner lists to
moderate lengths, losing arbitrarily little area by $L^1$
convergence. Choose the proportional sublists by rounding cumulative
counts, adjusting the fractions to give the same limiting area
$P$ on both sides. Discarding entries changes a profile in $L^1$
by exactly the area discarded, by containment. Thus the strict
intersection inequality persists. The selected profiles can be
made arbitrarily close to those of the prescribed fraction $Q/A$.
The remainders have the same accuracy. Indeed, on deleting rows
the column heights of the remainder are the original heights
minus those of the selected strip, and transposition preserves
area of symmetric difference. Since there are only finitely many
subtractions, all errors in the subsequent intersections can
be made arbitrarily small. We may pass to subsequences to take
limits of intermediate profiles and areas. Indeed, the partner
diagrams remain inside the originals, so no area can escape
along the axes.

\smallskip
\noindent\emph{The supply of target entries.}
Deleting columns of height $O(R)$ changes only the first $O(R)$
rows. Their short area before or after deletion is $O(RK)=o(n)$.
Thus the limiting areas at fixed short lengths and in the list
tending to infinity in the other direction are unchanged.

The total moderate area needed in the target is at most
$m/\theta-m<1-m$. We check that in either direction we can use
arbitrarily close to the entire remaining area outside the short
lists. Initially this area tends to $1-m$, the area of the limiting
diagram. Hence for any $\varepsilon>0$ a sufficiently large square
$[0,bR]^2$ leaves fewer than $\varepsilon n$ of these boxes outside.
This remains true after deletions, since surviving boxes move
towards the origin and short entries cannot become longer.

Inside this square the first $K$ columns contain at most $bRK$
boxes. Beyond them no short row contributes. A column of height
greater than $2bR$ has at least as many boxes outside the square
as inside it, and columns of height less than $cR$ contribute at
most $bcn$ boxes inside. Taking $b$ large and then $c>0$ small
gives the claim for columns. The same argument applies to rows.

\smallskip
\noindent\emph{Preserving corners.}
We must keep enough corners to apply Lemma~\ref{lem:last-short}
to the remainder. A corner survives if we keep its row and column,
since it remains the last box in both. This holds through any
sequence of row and column deletions. Mark $\Omega(R)$ corners with moderate
coordinates in each diagram. In the partners sample the marked
and unmarked entries separately in the same proportions when
forming the available sublists. We can bound the fraction of
marks lost at each subtraction by $Q/A$ plus an arbitrarily small
error. Indeed, take $P$ close to $Q$ and the truncation error
small. If the entries taken outside the sublist have area at most
$\varepsilon n$, they cost at most $(2c+\varepsilon/c)R$ marks.
Indeed at most $2cR$ marks have a coordinate below $cR$, and
every other marked entry costs at least $cR$ boxes. Take $c$
small and then $\varepsilon$ small.
The product of the intended remaining fractions $1-Q/A$ is at
least $1-m/\theta>0$. Thus a positive fraction of marks survives,
uniformly in the tolerance.

In the target protect $\lfloor c_*R\rfloor$ marked rows and their
columns from selection, with $c_*>0$ small enough that their
combined area fits in the strict surplus of moderate area. At each
of the finitely many subtractions release a separate group of
these marks, using at most half of them in all. Each group can
have $\Omega(R)$ marks, providing the distinct moderate lengths
required in the target. Indeed the coordinates can only decrease,
and again at most $2cR$ marks have either coordinate below $cR$.
Short deletions cost only $o(R)$ marks.

Let the tolerance tend to zero sufficiently slowly. The remaining
triple has size $(1-m/\theta+o(1))n$, has $\Omega(R)$ corners
in each diagram and has only $o(n)$ boxes in short entries.
Lemma~\ref{lem:last-short} and the semigroup property give a
contradiction.
\end{proof}

\section{Taking out two short lists at once}\label{sec:simultaneous}

Suppose the first two diagrams have columns of heights close to
$xR$ and $yR$, respectively, and the third has columns of height
just below $(x+y)R$. We use short columns in the first two diagrams
to make up the differences in area. The point is to split the
resulting triple into two triples, each involving only one short
list. To do so we will need rows of a prescribed total size.

\subsection{Choosing rows of a prescribed total size}

When many rows have the same length $w$, we need only a few
shorter rows to give the required residue modulo $w$.

\begin{lemma}\label{lem:row-residue}
Let $D$ be a fixed positive integer and $w:=Dp$ with $p$ prime
and $p\asymp R$. Suppose a list of $\Omega(R)$ integers in $[1,w]$
has maximum multiplicity $o(R)$. Every multiple of $D$ modulo $w$
is the sum of $o(R)$ entries of the list.
\end{lemma}

\begin{proof}
Sort within each residue class modulo $D$ and group consecutive
entries into packets of $D$, discarding fewer than $D^2$ entries.
Replace each packet by its mean, an integer in $[1,w]$. Two
packets in one class can have equal means only if all their entries
coincide. Thus the maximum multiplicity is still $o(R)$, even
modulo $p$, since each residue has only $D$ representatives in
$[1,w]$.

Fix a large integer $k$. Form disjoint blocks of $k$ means, each
block having $2^k$ distinct subset sums modulo $p$. To add an entry
to a block, avoid the differences of two subset sums already
formed. At most $4^k$ residues are forbidden, so we can continue
while a fixed positive fraction of the means remains.

By the Cauchy--Davenport theorem the subset sums from $h$ blocks
occupy at least $\min(p,1+h(2^k-1))$ residues. Hence
$h:=\lceil(p-1)/(2^k-1)\rceil$ blocks suffice. They require $Dkh$
original entries, an arbitrarily small fraction of $R$ for large
fixed $k$ and then large $n$. Let $k$ increase sufficiently
slowly. Restoring the packets multiplies the chosen sum by $D$,
as required.
\end{proof}

\begin{lemma}\label{lem:shorter-rows}
Suppose a diagram has $w\sim bR$ columns, $b>0$, of moderate
heights, and their scaled counting measures converge to
$f(s)\,ds$. Among the rows of length less than $w$ there is a
list of $\Omega(R)$ rows of maximum multiplicity $o(R)$.
\end{lemma}

\begin{proof}
Put $F(s):=\int_s^\infty f(v)\,dv$. The scaled length of row $j$
is $F(j/R)+o(1)$ uniformly in $j$, since the limiting distribution
is continuous. There is a compact set $E$ of positive length on
which $b/4<F<3b/4$ and $F'<0$. Indeed, $F$ is absolutely continuous
and drops by $b/2$ in this range, so the set of such points has
positive measure. By monotonicity $F$ is injective on $E$.

Choose the rows $j$ for which $[(j-1)/R,j/R]$ meets $E$. There
are $\Omega(R)$ such rows, all of length strictly between $0$
and $w$ for large $n$. If some length occurred $\Omega(R)$ times
along a subsequence, the first and last such rows would have
scaled indices a positive distance apart. Passing to limits would
give two distinct points of $E$ with the same value of $F$.
\end{proof}

\subsection{Two fixed heights}

\begin{lemma}\label{lem:mixed}
Fix positive integers $t,u$ and real numbers $x,y,b>0$. Let
\[
 0<\delta<\frac{\min(x,y)}{10},\qquad
 0<\tau y<\frac{x}{4},\qquad
 0<\eta<\frac{\min(\delta,\tau y)}{20}.
\]
In three diagrams suppose we are given lists of columns with
scaled heights in the respective intervals
\[
 [x-\eta,x+\eta],\qquad [y-\eta,y+\eta],\qquad
 [x+y-\delta-\eta,x+y-\delta+\eta].
\]
Suppose the scaled counting measures of the lists converge to
absolutely continuous measures of masses $b,(1+\tau)b,b$,
respectively. Write $\bar x,\bar y,\bar z$ for their mean heights
in scaled units. Put
\begin{equation}\label{eq:mixed-amounts}
       m_\lambda:=b(\bar z-\bar x),\qquad
       m_\mu:=b\bigl(\bar z-(1+\tau)\bar y\bigr).
\end{equation}
Suppose the columns of height $t$ in the first diagram and
height $u$ in the second have limiting areas, divided by $n$,
strictly greater than $m_\lambda$ and $m_\mu$, respectively.

There is a positive subtraction in directions $(\HH,\HH,\HH)$
using all but $o(R)$ entries of each given list, together with
columns of height $t$ in the first diagram and $u$ in the second.
Its size divided by $n$ tends to $b\bar z$, and the short areas
removed, divided by $n$, tend to $m_\lambda$ and $m_\mu$.
\end{lemma}

\begin{proof}
Choose $D$ divisible by $t$ and $u$ and, for each of these heights
at least two, by the base dimensions $a_0,p_0$ in
Lemma~\ref{lem:manyrows} with ratio one. Thus whenever $D\mid w,h$,
two rectangles of width $w$ and height $h$ form a positive triple
with the rectangle of equal area and height $t$ or $u$. For height
one this follows from the trivial representation.

Choose $w:=Dp\sim bR$ with $p$ prime so that
the first and third lists each have at least $w+D^2$ entries.
This is possible by the prime number theorem. Keep $w$ entries
in each of these lists. Divide the second list into a main list of
$w$ columns and a supplementary list of $(\tau b+o(1))R$ columns.
We require all four sums to be divisible by $D$ and both parts
of the second list to have limiting mean $\bar y$.

To this end, sort each list within residue classes modulo $D$
and form packets of $D$ as in Lemma~\ref{lem:row-residue}.
Keep whole packets. If the retained count in the second list is $v$,
put a fraction $w/v$ of its packets in the main list by rounding
cumulative counts in each residue class. Adjust the numbers by
$O(1)$ packets to obtain exactly $w$ entries. At any height at most
one packet per class straddles that height. Thus both parts have
the required limiting mean.

Let $U,V,Z$ denote the three retained sums and $Y$ the main sum
in the second list. Add $(Z-U)/t$ columns of height $t$ to the
first list and $(Z-V)/u$ columns of height $u$ to the second.
By~\eqref{eq:mixed-amounts}, $(Z-U)/n\to m_\lambda$ and
$(Z-V)/n\to m_\mu$. These limits are positive by the bounds on
$\delta,\tau,\eta$ and strictly below the available short areas.
Denote the resulting partitions of $Z$ by $\lambda,\mu,\nu$.
Put
\[
           d:=\frac{U+Y-Z}{w},\qquad e:=\frac{V-Y}{w}.
\]
We have $|d/R-\delta|\le3\eta+o(1)$ and
$|e/R-\tau y|\le\tau\eta+o(1)$. In particular both $d$ and $e$
are of order $R$. The quantities $wd$ and $we$ will be the
areas left over, up to rounding, after removing the two short lists.

\smallskip
\noindent\emph{Separating the short columns.}
We will use the decomposition
\begin{equation}\label{eq:mixed-split}
\begin{aligned}
 \lambda&=\lambda^{(1)}+_{\VV}\lambda^{(2)},&
 \mu&=\mu^{(1)}+_{\HH}\mu^{(2)},&
 \nu&=\nu^{(1)}+_{\VV}\nu^{(2)}.
\end{aligned}
\end{equation}
The first triple has size $Y$ and $\mu^{(1)}$ consists of the
main columns. Take the first $t$ rows of $\lambda$ in
$\lambda^{(1)}$, so it contains every added column of height $t$.
These rows have total size $wt+Z-U$. Thus we still need rows
of total length
\[
                 w(d-t)\ \text{ in }\lambda,\qquad
                 Y\ \text{ in }\nu .
\]
Both totals are multiples of $D$.

Call a row of length $w$ a \defn{full row}. Apply
Lemma~\ref{lem:shorter-rows} to the retained lists of $w$
moderate columns in the first and third diagrams. Adding the
short columns in $\lambda$ affects only the first $t$ rows,
all originally full. By Lemma~\ref{lem:row-residue} we may
choose $o(R)$ shorter rows in each diagram to obtain the two
required residues modulo $w$. They use $o(n)$ boxes. Complete
the two sums exactly with $d-t+o(R)$ and $Y/w+o(R)$ full rows,
respectively. There are enough, since the available counts are
at least $(x-\eta)R-t$ and $(x+y-\delta-\eta)R$, up to rounding,
whereas $d/R\le\delta+3\eta+o(1)$ and $Y/(wR)\le y+\eta+o(1)$.

\smallskip
\noindent\emph{The triple of size $Y$.}
Put
\[
       h_1:=D\left\lfloor\frac{Z-U}{wD}\right\rfloor
                 =Y/w-d+O(D).
\]
Take $h_1$ full rows from each of $\mu^{(1)},\nu^{(1)}$.
Indeed $\mu^{(1)}$ has at least $(y-\eta)R$ full rows up to
rounding, and $\nu^{(1)}$ has $Y/w+o(R)$ of them.
Take $wh_1/t$ columns of height $t$ from $\lambda^{(1)}$.
These three rectangles form a positive triple by our choice
of $D$. Fewer than $wD/t=O(R)$ added columns remain. Thus the
three remainders are balanced, of common size
$wd+O(wD)=\Theta(n)$, and \eqref{eq:geom} gives positivity.
Add in directions $(\HH,\VV,\VV)$.

\smallskip
\noindent\emph{The triple of size $Z-Y$.}
This time take
\[
       h_2:=D\left\lfloor\frac{Z-V}{wD}\right\rfloor
             = U/w-d-e+O(D)=(Z-Y)/w-e+O(D)
\]
full rows from each of $\lambda^{(2)},\nu^{(2)}$.
In fact the two counts of full rows are at least
\[
          (x-\eta)R-d+o(R),\qquad
          (x+y-\delta-\eta)R-Y/w+o(R),
\]
respectively. Both exceed $(Z-V)/w$ by at least
$e-2\eta R+o(R)=\Omega(R)$. Take $wh_2/u$ columns of height
$u$ from $\mu^{(2)}$ and apply the same rectangle argument.
The remainders are balanced of size $we+O(wD)=\Theta(n)$,
so \eqref{eq:geom} applies again. Add in directions
$(\VV,\HH,\VV)$, first within this triple and then in
\eqref{eq:mixed-split}. This proves the lemma.
\end{proof}

\subsection{One fixed height and one list of growing heights}

\begin{lemma}\label{lem:mixed-growing}
In Lemma~\ref{lem:mixed} replace the columns of height $u$ in the
second diagram by a list of short columns whose heights tend
uniformly to infinity. Assume the same strict inequality for their
total area, and suppose the second diagram has $\Omega(R)$ distinct
moderate column heights. The conclusion holds if we allow an
additional $o(n)$ boxes in moderate columns of the second diagram.
\end{lemma}

\begin{proof}
First suppose $\Omega(R)$ distinct moderate heights are available
outside the given second list. Divide them into three disjoint
sets, each with $\Omega(R)$ distinct heights. Choose $D$ as in
Lemma~\ref{lem:mixed} for height $t$ and include the divisors of
Lemma~\ref{lem:select} for these sets.

Follow the proof of Lemma~\ref{lem:mixed}, postponing the selection
of short columns in the second diagram. We can still split
$\lambda,\nu$ as in~\eqref{eq:mixed-split} and prove positivity of
the triple of size $Y$, since $\mu^{(1)}$ uses only the main
columns. The two partitions $\lambda^{(2)},\nu^{(2)}$ are balanced
of size $Z-Y$. Both have at least $(Z-V)/w$ full rows, with a
surplus of order $R$.

Choose $q\asymp n^{.41}$ divisible by $D$ and by the divisor in
Lemma~\ref{lem:packing} for the first set. Put
\[
 H:=\left\lfloor\frac{Z-V}{w}\right\rfloor-q,\qquad
 w':=q\bigl(\lfloor w/q\rfloor-1\bigr),\qquad r:=w-w'.
\]
Thus $H,w'\asymp R$ and $q\le r<2q$. Take $H$ full rows
in each of $\lambda^{(2)},\nu^{(2)}$ and divide both rectangles
horizontally into widths $w'$ and $r$. We have reduced both height
and width so that the two corrections $Z-V-wH$ and $rH$ are
large enough for Lemma~\ref{lem:select}.

Since $w'H/n\to m_\mu$, for sufficiently small fixed $\xi>0$
choose short columns of growing heights of total size
$(m_\mu-\xi+o(1))n$, stopping at the prescribed size up to an
error of at most $K$. By Lemma~\ref{lem:packing} for two identical
rectangles, those of width $w'$ give a positive triple with all
but $o(n)$ boxes of these columns and $(\xi+o(1))n$ boxes
from the first set of moderate columns. For the rectangles of
width $r$ take moderate columns of total size $rH$ from the
second set. Indeed $D\mid rH$ and $rH\asymp n^{.91}$. All three
diagrams are balanced, so \eqref{eq:geom} applies since
$.91\cdot5/3>3/2$. Add the two triples horizontally.

The two partners now have remainders of size $Z-Y-wH$.
Use all the supplementary columns of the second list, of size
$V-Y$, together with columns from the third set of total size
\[
             (Z-Y-wH)-(V-Y)=Z-V-wH\in[wq,w(q+1)).
\]
This is again a multiple of $D$ of order $n^{.91}$. The three
remainders are balanced of size $(V-Y)+O(wq)=\Theta(n)$, so
\eqref{eq:geom} gives positivity. Add in directions
$(\VV,\HH,\VV)$ to obtain the triple of size $Z-Y$, and again
in these directions to obtain the triple of size $Z$.

Finally, if the distinct heights overlap the given second list,
set aside a small fixed fraction of all three lists proportionally
throughout each. In the second list mark one representative of
each distinct height and round cumulative counts separately for
marked and unmarked entries. Thus a positive fraction of the
distinct heights is available outside the reduced list. Apply
the argument with $b$ reduced in the same proportion. Take
$\xi$ sufficiently small for this choice of lists. Let both
fractions tend to zero sufficiently slowly, fixing all divisors
at each accuracy before taking $n$ large. This omits only $o(R)$
of the given columns and uses only $o(n)$ additional moderate
boxes, as required.
\end{proof}

\section{Counting the remainders}\label{sec:cost}

\subsection{The choice of the two active labels}
By Proposition~\ref{prop:two-active} the family $\mathcal F_n$
has at least two active labels. If exactly two are active, let
$k$ be the inactive label. Otherwise choose $k$ with largest
projection entropy $h_k$. Write $i,j$ for the two remaining labels.
By conjugating two diagrams if necessary, we may assume that
$i,j$ both have positive limiting area in short columns. We use
$k$ for the second conjugation if only one of $i,j$ needs to be
transposed.

For each of $i,j$ choose a fixed short height of positive limiting
area if one exists. Otherwise use the list of short heights
tending uniformly to infinity. All our subtractions will be
horizontal. To apply Proposition~\ref{prop:fixed} or
Corollary~\ref{cor:div} to columns in all three diagrams, we
simply transpose both partner pieces.

For $l=i,j,k$ let $\sigma_l$ be the limiting measure for columns
and $f_l$ the density of its absolutely continuous part. Put
\begin{equation}\label{eq:marginal}
 p_l(x):=\log(1+1/f_l(x)),\qquad
 t:=\mathop{\rm ess\,inf}_{x\,>\,0}\frac{p_i(x)}x,\qquad
 u:=\mathop{\rm ess\,inf}_{x\,>\,0}\frac{p_j(x)}x,
\end{equation}
with $p_l(x):=\infty$ where $f_l(x)=0$. Since $h_i,h_j>0$,
both infima are finite by~\eqref{eq:entropy}. Order $i,j$ so
that $t\ge u$. From now on $t,u$ denote these infima. We will
see that $p_l(x)=h'(f_l(x))$ measures the loss in the logarithm
of the count per column removed near height $xR$.

\subsection{A lower bound on the number of remainders}

First choose columns without requiring the selections to have
equal size or to form a positive triple. In each diagram prescribe
a measure $\omega$ supported on a compact subinterval of $(0,\infty)$
with $0\le\omega\le(1-\varepsilon)\sigma$ for some $\varepsilon>0$,
suppressing the index $l$. Let $b$ be the density of its absolutely
continuous part and put
\[
                \mathcal C(\omega):=\int_0^\infty
                       \big(h(f)-h(f-b)\big)\,dx .
\]
In particular $\mathcal C(\omega)=0$ for a singular selection.

Subdivide a compact interval containing the support into bins $I$
whose endpoints have zero $\sigma$-measure. In each bin choose
$r:=\lfloor R\omega(I)\rfloor$ columns uniformly without replacement,
independently across bins and diagrams. For a fixed subdivision
this is possible for all large $n$, by the strict margin above.
Let the mesh tend to zero sufficiently slowly that every selection
has limiting measure $\omega$ and the total error in Stirling's
formula below is $o(R)$.

\begin{lemma}\label{lem:cost}
Suppose every such selection can be made into a positive subtraction
of size $(z+o(1))n$, $z>0$, by changing arbitrary short columns
and $o(n)$ boxes in other columns, counted in the multiset symmetric
difference. Then
\begin{equation}\label{eq:cost}
                     \sum_{l\,=\,i,j,k}\mathcal C(\omega_l)\ge Lz .
\end{equation}
\end{lemma}

\begin{proof}
Give each original triple mass one and distribute it among its
tentative remainders according to the probabilities above. To
bound the mass received by one remainder, fix one bin with $J$
possible heights. Write $z_1,\ldots,z_J$ for the remaining
multiplicities and $P:=r+\sum_a z_a$ for the original number of
columns in the bin. Summing over the removed multiplicities
$v_1,\ldots,v_J$ gives
\[
 \frac1{\binom Pr}
 \sum_{v_1+\dots+v_J\,=\,r}\prod_{a\,=\,1}^J\binom{z_a+v_a}{v_a}
 =\frac{\binom{P+J-1}r}{\binom Pr}
 =\frac{\binom{P+J-1}{J-1}}{\binom{P-r+J-1}{J-1}} .
\]
Indeed, the sum in the numerator is the coefficient of $y^r$ in
$(1-y)^{-(P-r+J)}$. The last quotient compares the numbers of
weak compositions before and after removal. Multiplying over
bins and diagrams bounds the mass of the remainder from above,
since we have dropped the requirement that the original triple
belong to $\mathcal F_n$.

For one diagram the logarithm of this product divided by $R$
tends to $\mathcal C(\omega)$. Indeed, apply the argument
for~\eqref{eq:entropy} to the numerator and denominator, with
limiting measures $\sigma$ and $\sigma-\omega$, respectively.
Dividing the total mass $|\mathcal F_n|$ by the bound for one
remainder gives at least
\[
             \exp\left(\left(B-\sum_{l\,=\,i,j,k}
                  \mathcal C(\omega_l)-o(1)\right)R\right)
\]
distinct tentative remainders.

Each actual remainder determines at most $\exp(o(R))$ tentative
ones. Indeed, record the short lists added and returned using
\eqref{eq:tails}. The other difference lists are partitions
of $o(n)$, so~\eqref{eq:hr} applies. Comparing with~\eqref{eq:loss}
gives~\eqref{eq:cost}.
\end{proof}

It suffices to make the normalized errors arbitrarily small
and then take a diagonal sequence.

\subsection{Removing a small area}
A \defn{test function} for a list is a bounded nonnegative measurable
function $b$ with compact support in $(0,\infty)$. We require
that $f$ be bounded above and bounded away from zero on $\{b>0\}$.
All integrals without limits are over $(0,\infty)$. For small
$\rho>0$ the measure $\rho b\,dx$ satisfies the strict margin
above. By differentiation under the integral sign,
\begin{equation}\label{eq:derivative}
     \lim_{\rho\downarrow0}
       \frac{\mathcal C(\rho b\,dx)}{\rho}=\int p(x)b(x)\,dx .
\end{equation}
The infimum of the right side over tests with $\int xb(x)\,dx=1$
is the essential infimum of $p(x)/x$. Indeed, intersect a set
where this ratio is close to its essential infimum with
$\{x\in[1/M,M]:f(x)\in[1/M,M]\}$ for $M$ large. A suitable multiple of
the indicator of this intersection gives the desired test.

\begin{lemma}\label{lem:singular}
If $k$ is inactive and $t+u<L$, then
\begin{equation}\label{eq:area}
                         \int x f_k(x)\,dx=1 .
\end{equation}
\end{lemma}

\begin{proof}
Otherwise, since $a_k=1$, the singular part of $\sigma_k$ has
positive first moment. Restrict it to a compact interval of
positive first moment and scale it down to first moment $\rho$.
In $i,j$ take $\rho$ times any fixed tests $b_i,b_j$ of first
moment one. Take $\rho$ small.
Each selection uses $O(\rho R)$ columns, since the supports
are bounded away from zero. Thus $\Omega(R)$ distinct moderate
heights remain available in each diagram.

To equalize the areas, let $D$ be a common multiple of the divisors
in Lemma~\ref{lem:select} for the three remaining sets of distinct
heights. Discard fewer than $D$ selected columns in each diagram
to make its selected area divisible by $D$, by grouping columns
with sum zero modulo $D$ as in Lemma~\ref{lem:last-short}. Use
Lemma~\ref{lem:select}\textup{(i)} to bring the three sums to a
common multiple of $D$ near $(\rho+\varepsilon)n$ and then let
$\varepsilon$ tend to zero slowly. All three pieces are balanced
of size $\Theta(n)$, so~\eqref{eq:geom} applies. The singular
selection contributes zero to~\eqref{eq:cost}. Divide by $\rho$
and let $\rho\downarrow0$. By~\eqref{eq:derivative},
$\int p_i b_i\,dx+\int p_j b_j\,dx\ge L$. Taking the two infima
gives $t+u\ge L$, a contradiction.
\end{proof}

\subsection{Using one short list}
For tests $b,c$ of first moment one in $j,k$, respectively, put
\[
 \Delta(b,c):=\frac12\int_0^\infty
        \left|\int_y^\infty(b(x)-c(x))\,dx\right|\,dy .
\]
Both tail functions have integral one. The integral of their
minimum is therefore $1-\Delta(b,c)$, the intersection area
of the two diagrams they describe.

\begin{lemma}\label{lem:test}
For every such pair of tests we have
\begin{equation}\label{eq:test}
      \int p_j b\,dx+\int p_k c\,dx+t\Delta(b,c)\ge L.
\end{equation}
If the chosen short heights in $i$ tend to infinity, we can omit
the last term. The analogous statements hold with $i,j$ and $t,u$
interchanged.
\end{lemma}

\begin{proof}
In the partners $j,k$ select columns with densities $\rho b,\rho c$,
respectively. Their limiting areas are $P:=\rho$ and their
intersection has area $J:=\rho(1-\Delta)$, where
$\Delta:=\Delta(b,c)$. Indeed the scaled row lengths converge to
$\rho$ times the tail functions, and the profiles have bounded
support and height. We have $J>0$ since both tails are positive
near zero. In the target $i$ select columns with density
$\rho\Delta a$ for a test $a$ of first moment one. This selection
is empty when $\Delta=0$.

Take $\rho$ small enough that the short list in $i$ has limiting
area greater than $\rho$ and each diagram has $\Omega(R)$ distinct
moderate heights outside the selection. Enlarge the target selection
by a set of distinct moderate columns of arbitrarily small positive
limiting area. This gives the strict inequalities
in~\eqref{eq:short-budgets}, even when $\Delta=0$.

Apply Proposition~\ref{prop:fixed} with the fraction used tending
to one. The partner areas approach $\rho$ and the moderate target
area approaches $P-J=\rho\Delta$. Since the pieces come from
the enlarged selections up to arbitrarily small errors, the
normalized symmetric differences also tend to zero. Thus
Lemma~\ref{lem:cost} applies with $z=\rho$. Divide~\eqref{eq:cost}
by $\rho$ and let $\rho\downarrow0$. By~\eqref{eq:derivative},
\[
       \int p_j b\,dx+\int p_k c\,dx+\Delta\int p_i a\,dx\ge L .
\]
Taking the infimum over $a$ proves~\eqref{eq:test}.

If the short heights in $i$ tend to infinity, Corollary~\ref{cor:div}
allows $J=P$. We then take the empty target selection and the
last term disappears.
\end{proof}

\subsection{Pointwise bounds from the integral inequality}
We claim that a single function $\phi$ with $\phi(0)=0$ and
Lipschitz constant at most $t/2$ satisfies
\[
         \int(p_j+\phi)b\,dx+\int(p_k-\phi)c\,dx\ge L
\]
for every pair of tests as above. For a fixed pair, the supremum
of $\int\phi(b-c)\,dx$ over such functions is $t\Delta(b,c)$.
Indeed, write $\phi(x)=\int_0^x\phi'(y)\,dy$, interchange the
integrals and choose the sign of $\phi'$ pointwise.

To see that the same $\phi$ works for all pairs, note that the
allowed functions form a compact convex set for locally uniform
convergence. For a finite collection of pairs the vector of left
sides ranges over a compact convex set. If it missed the orthant
with all coordinates at least $L$, strict separation would give
nonnegative weights summing to one for which the weighted average
is always below $L$. This contradicts~\eqref{eq:test} for the
corresponding convex combination of tests. Compactness now gives
the claim.

Put $\gamma:=\mathop{\rm ess\,inf}_{x\,>\,0}(p_j(x)+\phi(x))/x$.
As $|\phi(x)|\le tx/2$, the same test approximation used
after~\eqref{eq:derivative} applies. Since $b,c$ vary independently,
the essential infimum of $(p_k-\phi)/x$ is at least $L-\gamma$.
Thus $\psi_j(x):=\gamma x-\phi(x)$ and $\alpha_j:=\gamma-t/2$ satisfy
\begin{equation}\label{eq:slopes}
 p_j(x)\ge\psi_j(x),\qquad p_k(x)\ge Lx-\psi_j(x),\qquad
                  \alpha_j\le\psi_j'(x)\le\alpha_j+t
\end{equation}
almost everywhere. In particular $p_j(x)+p_k(x)\ge Lx$. Interchanging
$i,j$ gives a function $\psi_i$ with the analogous bounds and
$\alpha_i\le\psi_i'\le\alpha_i+u$. Both functions vanish at zero.

\subsection{Using both short lists}
The simultaneous subtraction in Section~\ref{sec:simultaneous}
lets us compare columns at two different scales.

\begin{lemma}\label{lem:comparison}
Almost everywhere on $(0,\infty)$ we have
\begin{equation}\label{eq:mix}
               p_i(x/2)+p_j(x/2)+p_k(x)\ge Lx .
\end{equation}
\end{lemma}

\begin{proof}
If both short lists have heights tending to infinity, the stronger
version of Lemma~\ref{lem:test} in the two orientations gives
$p_k(x)/x+\min(t,u)\ge L$ almost everywhere. This implies
\eqref{eq:mix}, since $p_i(x/2)+p_j(x/2)\ge(t+u)x/2$ almost
everywhere.

Otherwise put the label with a fixed short height first, interchanging
the active labels if necessary.

Fix $x$ such that $x/2$ is a Lebesgue point of $f_i,f_j$ and $x$
is a Lebesgue point of $f_k$. We may assume that the three values
are positive and finite. Use Lemma~\ref{lem:mixed} or
Lemma~\ref{lem:mixed-growing} with centers $x/2,x/2,x-\delta$,
$\tau:=2\delta/x$ and $\eta:=\delta/40$. In the central half of
each interval take a test supported where the density is within
a prescribed small tolerance of its value at the Lebesgue point.
For small $\delta$ these sets have positive measure, since even
the shifted interval has length comparable to its distance from
$x$. Normalize the three tests to have integrals $1,1+\tau,1$,
respectively, and multiply them by $\rho$.

For sufficiently fine bins every selected column lies in its
prescribed interval. For small $\rho$ the short lists suffice,
and the lemma gives a subtraction of normalized area tending to
$\rho\bar z$, with $|\bar z-x|\le\delta+\eta$. Write $b_i,b_j,b_k$
for the tests before multiplication by $\rho$. Divide~\eqref{eq:cost}
by $\rho$ and let $\rho\downarrow0$. By~\eqref{eq:derivative},
\[
          \int p_i b_i\,dx+\int p_j b_j\,dx+
          \int p_k b_k\,dx\ge L\bar z .
\]
Now let the tolerances and $\delta$ tend to zero. The integrals
of the tests tend to one and $p_l$ varies arbitrarily little on
$\{b_l>0\}$, since $z\mapsto\log(1+1/z)$ is
continuous for $z>0$. This proves~\eqref{eq:mix}.
\end{proof}

\subsection{Proof of the main result}
We use the two analytic inequalities proved in
Sections~\ref{sec:two-active} and~\ref{sec:three-active}.

\begin{proof}[Proof of Theorem~\ref{thm:full}]
By Proposition~\ref{prop:two-active}, at least two labels are
active. Suppose first that exactly two are active. Apply
Lemma~\ref{lem:two-active} using~\eqref{eq:marginal},
\eqref{eq:slopes} and~\eqref{eq:mix}. If $t+u<L$, the required
area equality follows from Lemma~\ref{lem:singular}. Thus
\[
             B\le\sum_{l\,=\,i,j,k}h_l
              \le\sum_{l\,=\,i,j,k}\int h(f_l(x))\,dx<2L .
\]
If all three are active, we have $h_i,h_j\le h_k$ by our choice
of $k$. Lemma~\ref{lem:three-active} then gives
$B\le h_i+h_j+h_k<2L$. Both cases contradict $B>4s>2L$.

Together with Theorem~\ref{thm:rate} this proves
$\log Z(n)=(4s+o(1))\sqrt n$. By~\eqref{eq:hr} we conclude that
\[
       \frac{Z(n)}{p(n)^3}=
       \exp\big((4s-6\beta+o(1))\sqrt n\big)
       =\exp\big(-(c_{\rm D}+o(1))\sqrt n\big).\qedhere
\]
\end{proof}

\subsection{Certificates of positivity}\label{sec:certificates}
The same proof gives a consequence for the decision problem.
Here the parts are written in unary.

\begin{corollary}\label{cor:certificates}
There is a language $\mathcal A\in\mathsf{NP}$ consisting entirely
of positive triples such that
\[
 \Prob\{(\lambda,\mu,\nu)\notin\mathcal A\}
       =\exp\bigl(-(c_{\rm D}+o(1))\sqrt n\bigr).
\]
\end{corollary}

\begin{proof}
A certificate for a triple of size $n$ is a binary tree of sums
as in Section~\ref{sec:semigroup}, with the given triple at the
root. At any node we allow permutations and conjugation of two
diagrams. The leaves have positive size and must pass one of the
following tests.
\begin{enumerate}
\item The triple satisfies~\eqref{eq:geom}, with a fixed admissible
rational constant and a fixed size threshold, or is positive by
the Saxl theorem or the trivial representation.
\item The triple is covered by~\eqref{eq:pencil-det}, or by
\eqref{eq:rectangle-dvir} or~\eqref{eq:pencil} with the smaller
triple on the right satisfying~\eqref{eq:geom}.
\item A fixed exact algorithm for $g$, stopped after $n$ steps,
returns a positive answer. The time allowance here uses the size
of the root.
\end{enumerate}
All tests take polynomial time. The leaf sizes sum to $n$, so
there are at most $2n-1$ nodes. The semigroup property proves
soundness. Let $\mathcal A$ consist of the triples admitting
such a certificate.

Every positive piece used in the proof above has a certificate
with this time allowance for all sufficiently large $n$. The only
existence argument requiring care is Lemma~\ref{lem:manyrows}.
For fixed $t,r$ its base triple is fixed, so the third test
eventually verifies it. The larger rectangles are sums of copies
of the base triple. At each fixed tolerance only finitely many
bases are needed, so we may let the tolerance decrease slowly
enough for all these tests to succeed.

Now count triples outside $\mathcal A$ in place of vanishing
triples in Sections~\ref{sec:families}--\ref{sec:cost}.
After removing any of the certified pieces, the remainder must
still lie outside $\mathcal A$. Indeed, a certificate for the
remainder would also work with the larger time allowance at the
original root, and we could add back the piece. Likewise, the
complete decompositions in Section~\ref{sec:one} give certificates
for the original triples. These are the only properties of
vanishing used in the upper bound. The lower bound follows since
every vanishing triple lies outside $\mathcal A$.
\end{proof}

\section{The inequality for two active labels}\label{sec:two-active}

We finish the proof by bounding the three integrals
in~\eqref{eq:entropy}. When exactly two labels are active and
$t+u<L$, the density $f_k$ accounts for the full area of diagram
$k$ by~\eqref{eq:area}. This equality lets us use either sign
for its area multiplier.

\subsection{The entropy bound}
Recall that $L=3.25825$ and $\beta=\pi/\sqrt6<1.28255$. All integrals
without limits are on $(0,\infty)$. Write
\[
 f(p):=\frac1{e^p-1},\qquad F(p):=-\log(1-e^{-p}),\qquad
 H(p):=F(p)+p f(p),
\]
with all three functions zero at infinity. Thus $f(p_l(x))=f_l(x)$
and $H(p_l(x))=h(f_l(x))$ by~\eqref{eq:marginal}.
Expanding in geometric series gives, for $v>0$,
\begin{equation}\label{eq:basic-integrals}
     \int xf(vx)\,dx=\frac{\beta^2}{v^2},\qquad
     \int H(vx)\,dx=\frac{2\beta^2}v .
\end{equation}

\begin{lemma}\label{lem:two-active}
Let $p_i,p_j,p_k$ be positive measurable functions, possibly infinite,
with $\int x f(p_l(x))\,dx\le1$ for $l=i,j,k$. Let $t\ge u\ge0$
be the finite essential infima of $p_i(x)/x$ and $p_j(x)/x$,
respectively. Suppose that almost everywhere
\begin{align*}
 p_i(x)&\ge tx,\qquad p_j(x)\ge ux,\qquad
 p_j(x)+p_k(x)\ge Lx,\\
 p_i(x/2)+p_j(x/2)+p_k(x)&\ge Lx.
\end{align*}
If $t+u<L$, suppose also that $\int x f(p_k(x))\,dx=1$ and there are
locally absolutely continuous functions $\psi_i,\psi_j$ on $[0,\infty)$
vanishing at zero such that, almost everywhere,
\[
 p_l(x)\ge\psi_l(x),\qquad p_k(x)\ge Lx-\psi_l(x)\quad(l=i,j),\qquad
 \psi_i'\in[\alpha_i,\alpha_i+u],\quad\psi_j'\in[\alpha_j,\alpha_j+t]
\]
for some real constants $\alpha_i,\alpha_j$. Then
\[
             \sum_{l\,=\,i,j,k}\int H(p_l(x))\,dx<2L.
\]
\end{lemma}

\subsection{Incorporating the area constraints}
To use an area bound, subtract a multiple of the area from
the entropy before maximizing pointwise. For $w:=\max(z,c)>0$ put
$G(z,c):=F(w)+(w-c)f(w)$. Since $H'(p)=p f'(p)$ and $f'<0$,
the maximum occurs at $w$. Thus
\begin{equation}\label{eq:envelope}
              G(z,c)=\max_{p\,\ge\,z,\ p\,>\,0}\{H(p)-c f(p)\}.
\end{equation}
In particular $G$ is nonincreasing in the first argument. If
$p(x)\ge v x$, $\int xf(p(x))\,dx\le1$ and $d\ge0$, then
\[
          \int H(p(x))\,dx\le d+\int G(vx,d\,x)\,dx .
\]
For an area equal to one the same argument allows any real $d$
with $\max(v,d)>0$.

We will integrate upper bounds using the trapezoidal rule.
For $a:=\max(v,d)>0$ the function
\[
      G(vx,d\,x)=F(ax)+(1-d/a)\,ax f(ax)
\]
is convex in $x$. Indeed, $F$ is convex and the second derivative of
$p f(p)$ is $-f'(p)(p\coth(p/2)-2)\ge0$. In particular $H$ is
convex and decreasing.

\subsection{Two preliminary estimates}\label{sec:preliminary}
If $t\ge1.94$, the integral for $i$ is at most $2\beta^2/1.94$.
For the other two, take $d:=.86$. Their sum is bounded by
\[
 2d+\int\max_{d\,\le\,b\,\le\,L/2}
       \{G(bx,d\,x)+G((L-b)x,d\,x)\}\,dx < 4.819.
\]
Indeed, $p_j(x)+p_k(x)\ge Lx$, so the smaller argument
may be bounded below by $bx$ and the larger by $(L-b)x$ for some
$b\le L/2$. If $b<d$ we can replace it by $d$, since $G$ is
constant below its cutoff. The resulting total is less than $2L$.

If $t<1.94$ and $t+u\ge L$, put $v:=L-1.94$ and $d:=.73$.
By~\eqref{eq:mix} and the bounds on $t,u$, the two values
$p_i(x/2),p_j(x/2)$ are each at least $vx/2$ and have
sum at least $bx$, where $b:=\max(L/2,L-p_k(x)/x)$. By convexity of
$H$, their total contribution at these arguments is at most
$H(vx/2)+H((b-v/2)x)$. Making the change of variables for these
two integrals bounds the sum of all three by
\[
 d+\frac{2\beta^2}v+
 \int\max_{L/2\,\le\,b\,\le\,L-d}\left\{
 \frac12 H((b-v/2)x)+G((L-b)x,d\,x)\right\}\,dx <6.515.
\]
We may stop at $b=L-d$ since beyond it $G$ stays constant.

We check the two numerical inequalities by finite upper sums.
Cover the range of $b$ by intervals
of length $.001$ with endpoints divisible by $.001$. In each interval
use its left endpoint in increasing arguments of $G$ or $H$ and its
right endpoint in decreasing arguments. The resulting maximum is
convex in $x$, so the trapezoidal sum with step $.001$ on $[.001,40]$
is an upper bound. In the first calculation the omitted integrand
is bounded by $2F(.86x)$. In the second it is bounded by
$1.5H(.73x)$. On the initial interval use $F(y)\le y-\log y$ and
$y f(y)\le1$. On the final interval use
$H(y)\le (1+y)e^{-y}/(1-e^{-y})$. Including these allowances gives bounds below $4.805$ and $6.500$,
respectively. We account for rounding in Section~\ref{sec:round}.

\subsection{Combining the two slope bounds}
It remains to consider $t<1.94$ and $t+u<L$. Put
\[
 S:=t+u,\qquad a:=\min(\alpha_i,\alpha_j),\qquad
 \psi:=\min(\psi_i,\psi_j),\qquad \sigma(x):=\psi(x)/x .
\]
Since $p_i\ge\psi_i\ge\alpha_i x$, we have $\alpha_i\le t$,
and similarly $\alpha_j\le u$. It follows that
\[
 a\le u\le t,\qquad a\le\psi'\le S\quad\text{a.e.},\qquad
                 a\le\sigma(x)\le a+t .
\]
For the last upper bound use the function whose lower slope is $a$.
Combining the two comparisons with $p_k$ gives
\begin{equation}\label{eq:combined}
 p_i(x)\ge x\max(t,\sigma(x)),\quad p_j(x)\ge x\max(u,\sigma(x)),\quad
 p_k(x)\ge x(L-\sigma(x)).
\end{equation}
In particular $p_k(x)\ge (L-a-t)x$. As $L-a-t>0$, the area
equality and~\eqref{eq:basic-integrals} imply
\[
         1=\int xf(p_k(x))\,dx\le\frac{\beta^2}{(L-a-t)^2},
         \qquad a\ge L-\beta-t>1.975-t .
\]

\subsection{Comparing consecutive scales}
Inequality~\eqref{eq:mix} involves both $x$ and $x/2$. We will
bound the integrals by keeping track of $\sigma(x)$ at consecutive
points of a geometric progression.
Fix $d\in\mathbb R$ and $e\ge0$. Use these multipliers for the
areas of $k$ and $j$, respectively. Changing variables in the
integrals for $i,j$ bounds the sum of the three entropies by
$d+e+\int V(x)\,dx$, where
\begin{align*}
 V(x):={}&H(p_k(x))-d\,x f(p_k(x))\\
 &+\tfrac12\left(H(p_i(x/2))+H(p_j(x/2))
                    -e\,x f(p_j(x/2))/2\right).
\end{align*}
Write $x=2^m y$, $2\le y\le4$. The integral is
$\int_2^4\sum_{m\,\in\,\mathbb Z}2^m V(2^m y)\,dy$.
The key is that $y/2\le2\le y$. The slope bounds relate every
pair $\sigma(y/2),\sigma(y)$ to the same value $\sigma(2)$. We
can therefore choose $d,e$ after specifying a small interval
containing $\sigma(2)$. They must then stay fixed throughout the
integral.

\subsection{A finite set of possible values}\label{sec:states}
Consider first a box of possible values of $(t,u,a)$. Round lower bounds
for $t,u,a$ down and upper bounds for $a+t,S$ up to multiples of $1/N$.
Denote their integer numerators by $T,U,A,B,D$, respectively.
The \defn{state} $r$ represents the interval $[r/N,(r+1)/N]$
of possible values of $\sigma$, where $A\le r<B$. If
$\sigma(x/2),\sigma(x)$ belong to states $r,w$, then
\begin{equation}\label{eq:adjacent}
              (A+r)/2-1\le w\le (D+r+1)/2 .
\end{equation}
Indeed, integrate the bounds on $\psi'$ from $x/2$ to $x$ and
divide by $x$. Let
$P:=\max(T,r)$ and $Q:=\max(U,r)$.
For $e>0$, applying~\eqref{eq:envelope} to~\eqref{eq:combined}
bounds $V(x)$ for this transition by
\[
 G((L-(w+1)/N)x,d\,x)+\tfrac12 H(Px/(2N))
                       +\tfrac12 G(Qx/(2N),e\,x/2).
\]
If $e=0$, use the maximum over integers $A\le b\le w$ of
\begin{equation}\label{eq:dyadic}
 G((L-(b+1)/N)x,d\,x)+\tfrac12 H(Qx/(2N))
              +\tfrac12 H(\max(P,2b-Q)x/(2N)).
\end{equation}
Indeed, choose $b$ so that $(L-p_k(x)/x)N$ lies in $[b,b+1]$,
taking $b=A$ if it lies below $A$. This is possible by
\eqref{eq:combined}. In units of $x/(2N)$ the two arguments for
$i,j$ are at least $P,Q$, and their sum is at least $2b$
by~\eqref{eq:mix} (or by $P+Q\ge2A$ when $b=A$). Since $H$ is
convex and decreasing and $P\ge Q$, the largest sum occurs when
the smaller argument stays at $Q$ and the other is $\max(P,2b-Q)$.
This proves~\eqref{eq:dyadic}.

For each interval $[y_0,y_1]$ of the uniform subdivision of $[2,4]$
into $M$ intervals, and each state containing $\sigma(2)$, impose also
compatibility at $x=y$. If the state of $\sigma(2)$ is $p$,
the possible states $r,w$ of $\sigma(y/2),\sigma(y)$ must intersect
the intervals with the following endpoints, in units of $1/N$,
\[
 \left[D-(D-p)4/y_0,\ A+(p+1-A)4/y_0\right],
 \quad
 \left[A+(p-A)2/y_1,\ D-(D-p-1)2/y_1\right].
\]
These bounds follow by integrating $A/N\le\psi'\le D/N$
over $[y/2,2]$ and $[2,y]$, respectively. Rounding the intervals
outwards only enlarges the set of states.

\subsection{Maximizing over the possible sequences}
Write $U_{r,w}(x)$ for the upper bound on $V(x)$ for a transition
from $r$ to $w$. For fixed $y$ we want to maximize the sum of
these bounds with weights $2^m$ for $-23\le m\le11$. To do so,
start with $D_{-24}(r):=0$ for every state $r$. Set
\begin{equation}\label{eq:recurrence}
 D_m(w):=\max_r\big\{D_{m-1}(r)+2^m U_{r,w}(2^m y)\big\},
\end{equation}
where $r,w$ must satisfy~\eqref{eq:adjacent} and, at $m=0$,
the two additional restrictions above. An empty maximum is
$-\infty$. Inductively, $D_m(w)$ is the largest sum through
scale $m$ ending at $w$. Thus we need $\max_w D_{11}(w)$.
For efficiency one may work from both ends, joining the two
partial sums at $m=0$. Only this last step depends on the state
of $\sigma(2)$.

For a fixed interval $[y_0,y_1]$ the allowed sequences are the
same throughout the interval. For each sequence the sum is convex
in $y$, by convexity of the functions in~\eqref{eq:envelope}
along rays. The maximum is therefore convex as well. Its integral
is bounded above by the length of the interval times the mean
of the two endpoint values.

\subsection{Subdivision and error bounds}\label{sec:round}
Since $t\ge a>1.975-t$, it suffices to examine
\[
              .98\le t\le1.94,\qquad 1.975-t\le a\le u\le t .
\]
For each box use one mesh $(N,M)$. For each possible state of
$\sigma(2)$ we need some choice of $(d,e)$ giving a trapezoidal
bound below $6.5155$, including $d+e$. Subdivide any box for
which the test fails. The calculation covers the region with
$2\,720$ terminal boxes. Section~\ref{sec:reproduce} gives the
finite lists of parameters and the subdivision procedure for
both lemmas.

\begin{proof}[Completion of the proof of Lemma~\ref{lem:two-active}]
It remains to bound the omitted tails and the rounding errors.
The smallest slope used for the active labels is at least $.01$. Whenever
$d\le0$ the lower slope used for $k$ is at least $.1$, and otherwise
$d\ge.15$. Also $d\ge-16$. For $x<2^{-22}$ the integrand is at
most
\[
 H(.1x)+160+H(.005x),
\]
whose integral there is below $.00006$. For $x>8192$ the bound
$H(.1x)+16x f(.1x)+H(.005x)$ contributes below $10^{-12}$.

\smallskip\noindent
\emph{Evaluating the integrands.}
We use IEEE 754 binary64 arithmetic with rounding to nearest,
evaluate $H(z)$ as $G(z,0)$ and add $10^{-9}$ to every computed
$G$. For $0<w\le60$, evaluate $1-e^{-w/1024}$ by its alternating
series through degree
$16$ and apply $v\mapsto v(2-v)$ ten times. The omitted term for
the series has relative size below $10^{-28}$. Each doubling has
relative condition number at most one on $(0,1]$.
For $F(w)$ write $1-e^{-w}=2^m z$ with
$1/2\le z<1$ and use the first $20$ terms of the series for
$2\operatorname{arctanh}((1-z)/(1+z))$. The positive argument is
at most $1/3$, so the tail is below $10^{-19}$. The argument $w$
has relative error below $10^{-13}$, including subtraction of a
slope from $L$, since the effective lower slope for $k$ is at
least $.1$. The effect of this input error on $G$ is below
$4\cdot10^{-11}$ by $|c|/w\le160$,
$w^2 |f'(w)|\le1$ and $wf(w)\le1$.
For the rounded inputs, allowing $2^{-52}$ per elementary operation
gives relative error below $5\cdot10^{-14}$ in $1-e^{-w}$.
Indeed in the alternating series the sum of the absolute values of
all terms is at most $1.07$ times the result, there are fewer than
$50$ arithmetic operations, and the ten doublings add at most
$30$ more operations with the condition number bound above.
This gives absolute error below $10^{-11}$ in $F(w)$, and below
$6\cdot10^{-10}$ in $(w-c)f(w)$ since
$|w-c|/(1-e^{-w})\le161(1+w)\le9821$.
For $w>60$ the entire expression is below $10^{-18}$.

\smallskip\noindent
\emph{Summing the errors.}
The added allowances contribute less than $.00002$ in the
finite chain integrals. Fewer than $2\cdot10^5$ additions or
multiplications along a maximizing path and in the final
sums contribute less than $.00001$ in total, even using
$10^5$ as an upper bound on sums of absolute values.
Consequently the sum of the three integrals is less than
\[
       6.5155+.00006+10^{-12}+.00002+.00001<6.5165=2L .
\]
\end{proof}

\section{The inequality for three active labels}\label{sec:three-active}

For the third active diagram we no longer have~\eqref{eq:area}.
Instead, our choice of $k$ gives two inequalities between the
projection entropies. We use these to bound a weighted sum of
the same integrals as before.

\begin{lemma}\label{lem:three-active}
Assume the hypotheses of Lemma~\ref{lem:two-active}, except
that we allow $\int xf(p_k(x))\,dx<1$ also when $t+u<L$.
Suppose that
\[
 h_l\le\int H(p_l(x))\,dx\quad(l=i,j,k),\qquad h_i,h_j\le h_k.
\]
Then $h_i+h_j+h_k<2L$.
\end{lemma}

\begin{proof}
Suppose to the contrary that the sum is at least $2L$. The estimates of
Section~\ref{sec:preliminary} still apply. We may therefore assume
$t<1.94$ and $t+u<L$. Since $h_k\ge 2L/3$,
a lower bound $p_k(x)\ge vx$ implies $v\le3\beta^2/L$.
Apply this with $v=L-a-t$ as in~\eqref{eq:combined} to get
$a\ge L-3\beta^2/L-t>1.74-t$.

\smallskip\noindent
\emph{Small lower slope.}
If $a\le .03$, then $t\ge1.71$. Partition $[1.71,1.95]$ into
intervals $[T,T+.01]$ with integral $100T$. For $t$ in this interval
we have $p_k(x)\ge (L-T-.04)x$ since $\sigma(x)\le a+t$. Using also
$p_j(x)+p_k(x)\ge Lx$, we get
\[
 h_i+h_j+h_k\le
 \frac{2\beta^2}T+.8+
 \int\max_{.8\,\le\,b\,\le\,T+.04}
  \left\{G(bx,.8x)+H((L-b)x)\right\}\,dx < 6.49.
\]
Use the same mesh and trapezoidal estimate as in
Section~\ref{sec:preliminary}. The two
omitted tails together contribute less than $.02001$ by comparison
with $2H(.8x)$. The computed upper bound is below $6.426$.

\smallskip\noindent
\emph{Weighting the three integrals.}
For $a\ge .03$ use the calculation in Section~\ref{sec:two-active}
with two additional weights.
For $0\le m\le1$ and $\ell+m\ge2$,
\[
 h_i+h_j+h_k\le h_i+m h_j+\ell h_k
                      -(\ell+m-2)\,2.17216 .
\]
Indeed the difference on the right is
$(1-m)(h_k-h_j)+(\ell+m-2)(h_k-2.17216)\ge0$.
Take $d,e\ge0$. Use multipliers $d$ and $me$ for the areas
of $k$ and $j$, respectively. This replaces the constant
$d+e$ by $d+me-(\ell+m-2)\,2.17216$ and the term
$G((L-(b+1)/N)x,d\,x)$ by
$\ell G((L-(b+1)/N)x,d\,x/\ell)$. The same change applies with $w$
in place of $b$ when $e>0$, and the term for $j$ then acquires a
factor $m$. For $e=0$ take the larger of the two possible endpoint
values for the active labels in~\eqref{eq:dyadic}. Explicitly, writing $z:=x/(2N)$,
the last two terms in~\eqref{eq:dyadic} become
\[
 \frac12\max\left\{
 mH(Qz)+H(\max(P,2b-Q)z),\quad
 H(Pz)+mH(\max(Q,2b-P)z)\right\}.
\]
When $d=0$, the expression to maximize is nondecreasing up to
$b=(P+Q)/2$ and convex thereafter, so the integer maximum is attained
at the last index or at one of the two indices adjacent to this
breakpoint, restricted to the allowed range.

\smallskip\noindent
\emph{The finite calculation.}
We now take $x=2^r y$ with
$y\in[c,2c]$ and $c$ chosen from $1.5$, $1.65$, $1.95$ and $2.15$.
Use $\sigma(c)$ in place of $\sigma(2)$ and replace $4/y_0$ and $2/y_1$
in the two interval bounds by $2c/y_0$ and $c/y_1$, respectively.
The scales run from $-20$ through $10$. All the slopes for the
active labels are at least $.02$ after rounding, and the effective
slope for $k$ is at least $.1$. The omitted tails are bounded by the
integral of $6H(.01x)$ over $x<2.1\cdot10^{-6}$ and $x>3000$,
which is less than $.0003$. The same numerical error estimates as
before apply, allowing a factor of five for the largest weight.
In particular the omitted tails and all rounding errors together
are less than $.0005$.
The program checks the bound $6.5155$ before these allowances by
subdivision of the region $1.74-t\le a\le u\le t\le1.94$,
$a\ge.03$. The meshes and multipliers are listed in
Section~\ref{sec:reproduce}. Boxes lying wholly in $t+u\ge L$ may be
discarded by the preliminary estimate. Each other accepted box has
a single choice of $N,M,c$, with the four weights chosen separately
for each possible state of $\sigma(c)$. The computation covered
$26\,556$ terminal boxes with no unresolved cases. Including the
error bounds, we obtain
\[
                h_i+h_j+h_k<6.5155+.0005<2L ,
\]
contrary to our assumption.
\end{proof}

\subsection{Reproducing the finite bounds}\label{sec:reproduce}
The ancillary files include Python programs for the finite checks.
Run \texttt{verifyKronDvir.py} for Section~\ref{sec:field-line},
\texttt{check\_preliminary.py} for the preliminary estimates and
\texttt{check\_boxes.py} for the two subdivisions below. The last
two use \texttt{dyadic.py} and NumPy. We recommend Numba to speed
up the calculation. The order in which bounds are tried affects the running time
and the number of boxes, but any successful bound suffices.

Use units of $1/200$ for the three coordinates $(t,u,a)$.
Start with six boxes in each calculation. The initial intervals
for $200t$ have endpoints $196+32j$ in the first calculation and
$172+36j$ in the second, for $0\le j\le6$. Take $200u\in[0,388]$
and $200a\in[0,388]$ or $[6,388]$, respectively.

\begin{enumerate}
\item[\textup{(i)}] Intersect a box with
$\kappa-t\le a\le u\le t$, for $\kappa=1.975$ or $1.74$,
respectively. Discard empty boxes and boxes contained in
$t+u\ge L$. Tighten the coordinate bounds and round outwards
to integers in the chosen units.
\item[\textup{(ii)}] Choose a mesh from the lists below and round
the slopes as in Section~\ref{sec:states}. Skip meshes with $A=0$.
For each state at the common point, evaluate~\eqref{eq:recurrence}
at the ends of every mesh interval. Sum the trapezoidal bounds,
add the constant term and minimize over the listed multipliers.
Accept the box if the maximum over the common states is below
$6.5155$. The same mesh must work for all states.
\item[\textup{(iii)}] If necessary, bisect the longest coordinate
interval, counting the length of the $a$-interval at half weight.
Round the midpoint down in the chosen units. Repeat on both closed
halves. Try coarse meshes first and the full list before stopping
at a box that cannot be split further.
\end{enumerate}

The following lists include all choices used in the calculation.
A bound for a box also holds for every smaller box. Indeed, at the
same mesh the admissible state intervals and transitions can only
shrink, and the lower bounds on the arguments can only increase.
Thus one may also check the unit boxes directly.

\smallskip\noindent
\emph{Two active labels.}
Use $(N,M)=(25,3),(40,4),(50,5),(100,7),(100,10)$.
For $e=0$ use
\[
 d\in\{-16,-9,-5,-3,-2,-1,-.5,-.2,0,.15,.3,.45,.6,.75\}.
\]
For $e>0$ use
\[
\begin{gathered}
 (d,e)\in\{(-.9,.4),(-.5,.7),(0,.8),(.35,.75),(.45,.95),\\
                 (.7,.9),(.8,.8),(.9,.9)\}.
\end{gathered}
\]
For $d\le0$ require $D/N\le3.158$.

\smallskip\noindent
\emph{Three active labels.}
For $c=1.5,1.95$ use $(N,M)=(25,3),(40,4),(50,5),(100,7),(100,9)$.
The additional choices are
\[
\begin{array}{c|l}
 c & (N,M)\\ \hline
 1.65 &(50,8),(100,14),(200,8),(200,11),(200,12)\\
 1.95 &(200,8),(200,15)\\
 2.15 &(200,9)
\end{array}
\]
Use the following three lists for $(d,e,\ell,m)$. For $d=0$
require $B/N\le3.158$.
\begin{itemize}
\item For $\ell=m=1$ take $e=0$ with
$d\in\{.2,.35,.45,.5,.55,.65,.9\}$, or take
\[
 (d,e)\in\{(0,.76),(.4,.74),(.6,.8),(.75,.87),(.78,.75),(.86,.86)\}.
\]
\item For $d=e=0$ take $m=1$ with
$\ell\in\{1,1.7,2,2.5,2.7,3,3.5,5\}$, or take
\[
 (\ell,m)\in\{(1.48,.85),(1.82,.66),(2,0),(2,.5),(2.15,.95),(2.2,.7)\}.
\]
\item The remaining choices of $(d,e,\ell,m)$ are
\[
\begin{gathered}
 (0,.78,1.27,.73),\quad (0,.8,1.5,.6),\quad(0,.8,1.7,.3),\\
 (.45,.75,1.12,.88),\quad(.5,0,1.4,1),\quad(.95,.8,1.2,.8).
\end{gathered}
\]
\end{itemize}

\subsection*{AI disclosure}
ChatGPT-6.3 Astra wrote this entire manuscript, developed the
mathematical arguments and wrote the programs used in the proofs.
The author posed the problem and directed the revisions. He
claims no credit for the mathematical results. The arguments
and computations have not been independently verified.

\microtypesetup{deactivate}

\end{document}